\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville signs and divisors in intervals for quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\question}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\HH}{\mathcal H}
\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}

\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rd}{\mathfrak d}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\rv}{\mathfrak v}

\newcommand{\prob}{\mathbb P}
\newcommand{\HHp}{\mathcal H^*}

\newcommand{\field}{\mathbb K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cS}{\mathcal S}

\newcommand{\cT}{\mathcal T}

\newcommand{\LL}{\Lambda}
\newcommand{\ee}{\mathrm e}

\begin{document}
\begin{center}
{\LARGE\bfseries Liouville signs and divisors in intervals\\[3pt]
for quadratic values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $P\in\Z[x]$ be quadratic, irreducible over $\Q$, with positive
leading coefficient. For the Liouville function $\lambda$
and each sign $s=\pm1$ we prove
\[
                \#\{X<n\le2X:\lambda(P(n))=s\}\gg_P X .
\]
This holds in particular for $P(n)=n^2+1$. The same lower
bound holds for the M\"obius function if no prime square
divides every value. For Liouville this gives positive
lower density of each sign. The predicted density $1/2$
remains open.

We construct four arguments at which the Liouville signs
have product $-1$. Exchanging prime factors in two
pairs of divisors lets us vary the sizes of the divisors
over a range of powers of $X$. A second moment bounds
how often we can return to a single argument.

We also prove the quadratic case of a conjecture of Ford and
Qian. The number of $n\le X$ for which $P(n)$ has a divisor
in $(X/2,X]$ has order
\[
 \frac{X}{(\log X)^\delta(\log\log X)^{3/2}},
     \qquad \delta=1-\frac{1+\log\log 2}{\log 2}.
\]
We compare the counts for $P$ with those for ordinary integers
in intervals of divisors up to $X^{2-\eps}$ for each fixed
$\eps>0$.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.17em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Two questions about the same divisors}\label{sec:values}

The single identity $17^2+1=5\cdot58$ will give us two
pairs of arguments for $n^2+1$. The pairs share the
factor $481=13\cdot37$ at an intermediate step,
\[
           49^2+2^2=5\cdot481,\qquad
                   167^2+3^2=58\cdot481 .
\]
Exchange $5$ with $13$ on the left and $29$ with $37$
on the right. The products are now $13\cdot185$ and
$74\cdot377$. Subtracting twice the argument from the
sum of the factors gives
\[
      13+185-2\cdot49=2^2\cdot25,\qquad
      74+377-2\cdot167=3^2\cdot13 .
\]
This supplies the common factors in the two pairs
\[
 \begin{array}{ll}
     18^2+1=13\cdot25,&68^2+1=185\cdot25,\\
     31^2+1=74\cdot13,&70^2+1=377\cdot13 .
 \end{array}
\]
The product of these four values is $5\cdot58$ times
a square. As $5\cdot58$ has three prime factors, we know
before evaluating any of the four signs that one row
has opposite Liouville signs.

To get a positive proportion of each sign we will need
many initial products, control over all four arguments
and a bound on the number of ways to reach any one of
them. The exchanges of primes will allow us to obtain
this last bound.

Throughout, fix
\begin{equation}\label{eq:P}
 P(n)=An^2+Bn+C\in\Z[n],\quad A>0,\quad
          \Delta=B^2-4AC\text{ not a square}.
\end{equation}
Write $\omega$ and $\Omega$ for the number of prime factors
without and with multiplicity, $\lambda=(-1)^\Omega$ for
Liouville's function and $\mu$ for the M\"obius function.
In a sum over arguments we omit the finitely many $n\ge1$
with $P(n)\le0$.
Write $L=\log X$, $\ell=\log L$, with natural logarithms.

\begin{thm}\label{th:sign}
For every fixed $0<a<b$ and each $s=\pm1$,
\begin{equation}\label{eq:sign}
           \#\{aX<n\le bX:\lambda(P(n))=s\}\gg_{P,a,b} X .
\end{equation}
The same statement holds with $\mu$ in place of $\lambda$ if
\begin{equation}\label{eq:sf}
       \text{for every prime }p\text{ there exists }n\in\Z
                     \text{ with }p^2\nmid P(n).
\end{equation}
\end{thm}

Thus each Liouville sign has positive lower density.
Replacing $P(n)$ by $P(an+b)$ gives the same
Liouville bound in every fixed arithmetic progression, with
constants allowed to depend on the progression. For M\"obius
one applies \eqref{eq:sf} to the polynomial after substitution.
For example, $\mu(n^2+1)$ vanishes throughout $n\equiv7\bmod25$.
The theorem gives both signs on the even integers and on the
odd integers. In particular for some $\eta_P>0$ we have
\[
           \limsup_{X\to\infty}\frac1X
                       \abs{\sum_{n\le X}\lambda(P(n))}
                                                  \le1-\eta_P .
\]
Polynomial Chowla predicts that the left side is zero,
or equivalently that each sign has density $1/2$.
The theorem does not establish a limiting density.

\question{How many arguments have a divisor in the required range?}
For an interval $\cI$ write
\[
 N_P(\cI;y,z)=\#\{n\in\cI\cap\Z:\exists\,d\mid P(n),\ y<d\le z\}.
\]
Write $H_P(X,y,z)=N_P((0,X];y,z)$ and use $H_0(X,y,z)$
for the corresponding count for $P(n)=n$.
One can also restrict the two counts for the quadratic to
squarefree values, meaning $p^2\nmid P(n)$ for every prime $p$.

\begin{thm}\label{th:unsigned}
Fix $0<\eps<1$ and put $\sigma=\eps/100000$.
Suppose
\[
  X^\eps\le y<z\le X^{2-\eps},\qquad
  \log(z/y)\ge X^{-\sigma},\qquad
  \cI\subset[X/2,2X],\qquad |\cI|\ge X^{1-\sigma}.
\]
Then uniformly for large $X$,
\begin{equation}\label{eq:unsigned}
 \frac{H_P(X,y,z)}{X}\asymp_{P,\eps}
 \frac{N_P(\cI;y,z)}{|\cI|}\asymp_{P,\eps}
                       \frac{H_0(X^5,y,z)}{X^5}.
\end{equation}
Under \eqref{eq:sf}, both counts for $P$ may be restricted
to squarefree values.
\end{thm}

The reference height $X^5$ keeps the comparison with integers
away from the end of their range, even when $y>X$.
Ford's theorem \cite[Theorem~1(v)]{Ford} gives an explicit
estimate for the last member of \eqref{eq:unsigned}.
For example, if $z/y$ stays in a compact subinterval of
$(1,\infty)$, all three quantities are of order
$L^{-\delta}\ell^{-3/2}$, where
\[
                \delta=1-\frac{1+\log\log 2}{\log 2}
                               =0.086071332\ldots .
\]
In particular
\begin{equation}\label{eq:FQ}
           H_P(X,X/2,X)\asymp_P
                         \frac{X}{L^\delta\ell^{3/2}} .
\end{equation}
Ford and Qian \cite[after Corollary~2, p.~3 of the preprint]{FQ}
conjectured this estimate for irreducible polynomials of
degree at least two. Theorem~\ref{th:unsigned} gives the
quadratic case.

This also explains a restriction on a proof of
Theorem~\ref{th:sign} by factorisation. For any fixed
$0<\theta<1$, even allowing every divisor in
$[X\exp(-L^\theta),X\exp(L^\theta)]$ would give only
a set of density zero by \eqref{eq:unsigned} and
\cite[Theorem~1(v)]{Ford}. In our construction each
of the four arguments will have a divisor of size
comparable to $KX$, where $K$ ranges over dyadic
numbers between $X^{\theta_0}$ and $X^{2\theta_0}$
for a sufficiently small fixed $\theta_0>0$.
There are of order $L$ scales. Their number will
cancel a factor of order $L$ in the bound for the
multiplicity of a single argument.

\subsect{Other completely multiplicative signs}
There is a dichotomy which does not require the function
to resemble Liouville at the primes.
Take $n_*$ large enough that $An+(B+\sqrt\Delta)/2$ is
totally positive in the real case for $n\ge n_*$, and
$P(n)>0$ there in either case.

\begin{thm}\label{th:general}
Let $f:\mathbb N_{>0}\to\{\pm1\}$ be completely
multiplicative. If $f(P(n))$ takes both signs for
$n\ge n_*$, then \eqref{eq:sign} holds with $f$
in place of $\lambda$, with constants allowed to depend
also on $f$. If both signs occur on squarefree values
with $n\ge n_*$, the lower bounds hold on squarefree values.
\end{thm}

Section~\ref{sec:places} gives a finite ray class obstruction
to the construction and a sufficient condition for uniformity
in $f$. In the obstructed case each sign attained beyond the
threshold persists on an arithmetic progression. The possibility
of a constant sign matters. For example, take $f(2)=-1$ and
$f(p)=(-1)^{(p-1)/2}$ at odd primes. Then $f(n^2+5)=1$ for
all $n$, by considering even and odd $n$ separately
\cite[Section~1]{Farey}.

\subsect{Earlier work}
Cassaigne, Ferenczi, Mauduit, Rivat and S\'ark\"ozy
\cite[Conjectures~1 and 2, p.~349]{CFMRS} discuss the
infinitude of the two signs at polynomial arguments and
Chowla's prediction. For quadratics, Borwein, Choi and
Ganguli \cite[Theorems~2.2--2.4]{BCG} give constructions
using Pell equations and polynomial identities.
Srinivasan \cite{Sri15,Sri} treats families of irreducible
quadratics, including $n^2+D$ for all fixed nonzero $D$.
Ter\"av\"ainen \cite[Theorem~2.3]{Ter} proves infinitude for
products of distinct translates of $n^2+1$.
At rational arguments, Hajdu and Hajdu
\cite[Theorem~2.1]{Hajdu} prove that both sign sets
are dense in a real half-line for the quadratics
under consideration here. For results in which the
coefficients vary see Browning,
Sofos and Ter\"av\"ainen \cite[Theorem~1.5]{BST}.
The question of recovering a multiplicative function from
quadratic values was studied by Feh\'er and K\'atai
\cite{FK,FK2}.

Two recent preprints concern the example $n^2+1$.
Wang \cite[Theorem~4.1]{Wang} gives a simultaneous
prescription of the sign and of the small prime divisors
by negative Pell equations. Lin \cite[Theorem~1 and
Section~6]{Lin} proposes a construction of $\gg X$
disjoint pairs of arguments $n,m\le X$ with
$n^2+1=dq$ and $m^2+1=2dV$, where $q$ is prime
and $\Omega(V)\le3$. The signs would be opposite
for $\Omega(V)$ odd, a further condition in that
pairing. Here the initial product with negative sign
is obtained in a quadratic field. We transfer that
sign to a product of four values, with two pairs
of arguments sharing factors as in the opening example.

In the preprint \cite[Theorem~1.1]{Farey} we obtained a
lower bound $XL^{-(2\log 2-1)+o(1)}$ for both signs on
monic quadratics. That proof works with a bounded range
of ratios for the two factors. Here we retain the angular
argument after imposing a condition on generators in a
quadratic field. The part that spreads the divisors over
many scales starts with the two exchanges of primes
seen above. Theorem~\ref{th:general} concerns a fixed
function. The distance condition in
\cite[Theorem~1.2]{Farey} also treats certain functions
varying with $X$.

For the divisor problem, Tenenbaum \cite[Theorem~1]{Ten}
obtained a lower bound for $H_P(X,X/2,X)$ with exponent
$2\log 2-1+o(1)$, as recorded in \cite[(1.2)]{FQ}.
Ford and Qian \cite[Theorem~1]{FQ} established the comparison
with integers for irreducible polynomials of arbitrary degree
at least two, with $y\le X^{1-\eta_0}$ for fixed $\eta_0>0$
and a logarithmic lower bound on the relative width.
We use their result within this range. The new comparison
across positions comes from counting the factorisations in
\eqref{eq:unsigned} with small prime divisors specified.
Their multiplicity is governed by the union of intervals
used by Ford \cite{Ford} and Ford and Qian \cite{FQ}.
For asymptotic formulae for ordinary integers when
$z/y$ tends to infinity see Haddad \cite[Theorem~1]{Haddad}.
Our quadratic comparison gives the order of magnitude.

\subsect{Reading the proof}
Section~\ref{sec:incidence} gives a common estimate on
integer matrices. Sections~\ref{sec:windows} and \ref{sec:length}
then prove Theorem~\ref{th:unsigned}. The argument chooses
one way of assigning small primes to a divisor. The sign
problem needs a supply of different assignments. In
Section~\ref{sec:plan} we give the general identity behind
the example and explain why one more index will be available
when we count backwards from a single argument. In the
last count we can vary this index at a fixed factorisation.

\section{Two columns of prescribed determinant}\label{sec:incidence}

Set
\[
  \alpha=\frac{B+\sqrt\Delta}{2},\qquad \field=\Q(\sqrt\Delta),
     \qquad Q_0(x,y)=\NN(x+y\alpha)=x^2+Bxy+ACy^2,
\]
where $\NN$ is the field norm. Use the positive square root
or the root with positive imaginary part. For $k\ge1$ put
\[
 G_k(m)=Q_0(m,k),\qquad G_k(Akn)=Ak^2P(n).
\]
An \emph{incidence} at $k$ is a triple of positive integers
$(m,d,e)$ with $de=G_k(m)$. We will use the following ranges.
Implicit constants in a size condition are fixed throughout
an estimate.
\begin{align}
 &k=1,\quad m\asymp X,\quad d\asymp Y,\quad e\asymp X^2/Y,
       \qquad X^\eps\ll Y\ll X^{2-\eps},
                                      \label{eq:onerange}\\
 &1\le k\ll L,\quad m,d,e\asymp Y,\quad
          X\ll Y\ll XL,\qquad (d,k)=1 .\label{eq:krange}
\end{align}

\subsect{A bounded list of forms}
Take $m_1\equiv m/k\bmod d$, so $d\mid G_1(m_1)$.
The form $Q_0$ is integral on the unimodular lattice with basis
\[
             v_0=(\sqrt d,0),\qquad
             w_1=(m_1/\sqrt d,1/\sqrt d).
\]
Its expression on this basis has coefficients
$d,2m_1+B,G_1(m_1)/d$ and nonsquare discriminant $\Delta$.
Thus its absolute value on every nonzero lattice vector is
at least one. The shortest vector has length bounded below
in terms of $P$, including when $Q_0$ is indefinite.
Its length is bounded above absolutely by Minkowski's theorem.
Complete it to an oriented basis and reduce the component of
the second vector parallel to it by integer subtraction.
The orthogonal component has length the reciprocal of the
first length. Hence the basis and its inverse are bounded.

In this basis $Q_0$ becomes an integral form $Q$ from a fixed
finite list of discriminant $\Delta$. The coordinates $v,w$
of $v_0$ and
\[
          w_0=(m/\sqrt d,k/\sqrt d)
                =kw_1+\frac{m-km_1}{d}v_0
\]
satisfy
\begin{equation}\label{eq:columns}
 \det(v,w)=k,\quad v\ \text{primitive},\quad
 Q(v)=d,\quad Q(w)=e,\quad Q(v+w)-d-e=2m+kB.
\end{equation}
Primitive means that the two entries are coprime. Conversely
these columns determine the incidence. For any integral
columns of determinant $k$ the cross term has parity $kB$,
since the middle coefficient of $Q$ has parity $B$.
The discriminant identity then gives $de=G_k(m)$.
To get upper bounds we can sum over the list of forms and
over boxes containing the columns.

\begin{lem}\label{lem:box}
Write $g=(v,w)=\left(\begin{smallmatrix}a&u\\c&b\end{smallmatrix}\right)$.
Let $a\in I_a,\ u\in I_u,\ c\in I_c$ be interval conditions
with $a\asymp\sqrt R$, $|c|\ll\sqrt R$, $|u|\ll Z/\sqrt R$,
where $1\le R\le Z$ and $Z$ is large. Prescribe
$\det g=k$, $(a,c)=1$ and one class modulo $q$ of determinant
$k$ with primitive first column modulo $q$, meaning
$(a,c,q)=1$ there. Put
\[
                  J(q)=q^3\prod_{p\mid q}(1-p^{-2}).
\]
The number of matrices is
\begin{equation}\label{eq:box}
 \frac{|I_u||I_c|\int_{I_a}dt/t}{\zeta(2)J(q)}
      +O_\xi\big(\sqrt k\,Z^{1+\xi}R^{-1/4}\big)
\end{equation}
for every $\xi>0$, uniformly for $1\le q\le Z$.
There are $J(q)$ admissible classes.
\end{lem}

\begin{proof}
There are $q^2\prod_{p\mid q}(1-p^{-2})$ first columns
and exactly $q$ solutions for the second for each of these.
Denote the prescribed entries by $a_*,u_*,c_*,b_*$.
Fix $a\equiv a_*\bmod q$ and set $u=u_*+qr,\ c=c_*+qs$.
We need
\[
      qrs+c_*r+u_*s+(k+u_*c_*-ab_*)/q\equiv0\bmod a
\]
together with $(a,c)=1$. Write $a=a_0a_1$ with $a_1$
supported on primes dividing $q$ and $(a_0,q)=1$.
Modulo $a_1$, $c$ is a unit and each $s$ gives a unique
$r$. Modulo $a_0$, $c$ runs over the units and $u=-k/c$.
Thus there are $a_1\varphi(a_0)$ complete solutions. For
additive frequencies $(j,l)$ on $(r,s)$ modulo $a$, the
complete sum is bounded by
\[
 a_1\tau(a_0)\sqrt{a_0(kj,l,a_0)}
       \le a_1\tau(a_0)\sqrt{k a_0(j,l,a_0)}
\]
by the Weil bound for Kloosterman sums, for instance
\cite[Lemma~10.4]{Maynard}. Here $\tau$ counts divisors.

Complete both intervals with their multiplicities modulo $a$.
For a nonzero centred frequency $j$ the normalised Fourier
coefficient is $O(1/|j|)$. At zero the two bounds are
$O(Z/R)$ and $O(1)$. In the sum with $(j,l)\ne(0,0)$ expand
the factor $\sqrt{(j,l,a_0)}$ by the majorant
$\sum_{t\mid(j,l,a_0)}\sqrt t$. A nonzero frequency divisible
by $t$ gives a harmonic sum $O(\log(2Z)/t)$.
Thus the error for this $a$ is
$\ll_\xi (Z/R)\sqrt{ka a_1}\,Z^\xi$.
Sum using
\[
  \sum_{a\ll\sqrt R}\sqrt{a_1}
     \ll \sqrt R\prod_{p\mid q}(1-p^{-1/2})^{-1}
                  \ll_\xi\sqrt R\,Z^\xi ,
\]
where the last estimate follows by separating the bounded
primes. This suffices after decreasing $\xi$.

The constant term, with a rounding error $O(Z/R)$ per $a$, is
\[
       \frac{|I_u||I_c|}{q^2 a}
                  \sum_{\substack{t\mid a\\(t,q)=1}}\frac{\mu(t)}t .
\]
For $t$ prime to $q$ the sum of $1/a$ over $I_a$ subject to
$t\mid a$ and $a\equiv a_*\bmod q$ is
$(qt)^{-1}\int_{I_a}ds/s+O(R^{-1/2})$.
Sum in $t\ll\sqrt R$ and extend the main term series to
infinity. This costs $O(ZR^{-1/2}\log(2Z))$ and gives
\eqref{eq:box}.
\end{proof}

\subsect{The two normalisations}
In \eqref{eq:onerange} take $Z=X$, $R=\min(Y,X^2/Y)$.
Exchange columns if necessary and then reflect the second
row to restore determinant one, changing $Q$ accordingly.
Both columns are primitive. In \eqref{eq:krange} take $Z=R=Y$.
In either case we may permute the two rows with a sign change
to place a large positive entry in the first position.
The resulting boxes satisfy Lemma~\ref{lem:box} by the bounds
on the short basis. Their main terms summed over all
classes are $O(Z)$.

\subsect{The local distribution}
Let $p\nmid2k\Delta$ be split in $\field$. For a uniform
matrix of determinant $k$ modulo $p$, the triple
$(m,d,e)$ from \eqref{eq:columns} is uniform on
\begin{equation}\label{eq:fibre}
                  de=G_k(m)\quad\text{over }\mathbb F_p.
\end{equation}
Indeed, write the split form as a product of two independent
linear forms. In these coordinates the determinant is a fixed
nonzero element. When $d\ne0$ there are $p-1$ choices for the
first column and the determinant and cross term determine
the second. When $d=0$ the first column lies on one of the
two axes away from the origin. The cross term specifies
which axis, and for each of the $p-1$ possibilities the
determinant and $e$ specify the other column.
There are $p(p+1)$ triples.

In particular $\prob(p\mid d)=\prob(p\mid e)=2/(p+1)$
and the intersection has probability $2/(p(p+1))$.
If only the first norm vanishes modulo $p$, in the uniform
lift to modulus $p^2$ its quotient by $p$ is uniform modulo $p$.
Indeed adding $pt$ times the second column to the first
changes that quotient by $t(2m+kB)$ modulo $p$, with nonzero
coefficient. The same holds with the columns exchanged. Hence
\begin{equation}\label{eq:local}
 \begin{split}
  g(p):=\prob(p\parallel de)&=\frac{4(p-1)}{p(p+1)}(1-1/p),\\
  \prob(p\mid de)&=\frac4{p+1}-\frac2{p(p+1)},\qquad
  \prob(p^2\mid de)\ll p^{-2}.
 \end{split}
\end{equation}
Here $p\parallel de$ means $p\mid de$ but $p^2\nmid de$.
In this event $p$ belongs to either factor with equal
probability. At inert primes outside $2k\Delta$ neither norm
can vanish, since both columns are nonzero.
The Chinese remainder theorem makes all these local laws
independent in the main term of \eqref{eq:box}.

\section{Counting once for each exterior divisor}\label{sec:windows}

We first prove the estimate without prescribing a sign.
Fix $\eps$ as in Theorem~\ref{th:unsigned}. We allow
$\eta=\log(z/y)\ge X^{-\eps/10000}$ and
$h=|\cI|\ge X^{1-\eps/10000}$, with the other conditions
unchanged. The extra room will be used to sum over intervals.

\subsect{The measure in the divisor variable}
In \eqref{eq:onerange} take $m\in A\cI$ and
$\log d\in J\subset[\log Y,\log(2Y)]$.
In the main term of Lemma~\ref{lem:box} the relevant volume
is comparable to $h|J|$. We give the upper and lower
constructions, as the lower estimate must enforce $A\mid m$
and $d\mid P(m/A)$.

As in Section~\ref{sec:incidence}, $R=\min(Y,X^2/Y)$ and
the first column is the shorter one up to constants.
In coordinates
\[
 a=\sqrt R\,s,\qquad c=\sqrt R\,t,\qquad u=Xz_1/\sqrt R
\]
the volume element in the numerator of \eqref{eq:box} is
$X\dd s\dd t\dd z_1/s$. Set $q_*=Q(s,t)$, $w_*=z_1/s$.
The image $(m/X,d/Y)$ is, to within $O_P(1/X)$ in each
coordinate,
\begin{equation}\label{eq:chart}
    \begin{cases}
     (w_*q_*,q_*)&(Y\le X),\\
     (w_*q_*,w_*^2 q_*)&(Y>X).
    \end{cases}
\end{equation}
Indeed, for determinant one the second column is $u/a$
times the first plus $(0,1/a)$. The cross term has an error
$O(1)$ in this approximation, the second norm an error
$O(X/R)$.

In the region contributing to the count, $s,w_*,q_*$ are
bounded above and bounded away from zero. This follows
from the bounded coordinates, $s\asymp1$, $m/X\asymp1$
and positivity of the normalised divisor. The absolute
Jacobian from $(q_*,w_*)$ in \eqref{eq:chart} is $q_*$
or $w_*^2q_*$. Using $t/s$ as the third coordinate and
$q_*=s^2Q(1,t/s)$ gives a bounded density, after division
by $X$, in the variables $m/X,\log(d/Y),t/s$. These bounds
remain valid on small enlargements. Thus the volume for
the continuous constraints is $O(h|J|)$ in each of the
finitely many boxes.

For the lower estimate use $Q_0$ and, after an exchange
and reflection if needed, take $t/s$ in a small fixed
interval around zero. For every allowed pair in the image
of \eqref{eq:chart} the inverse on the positive branch
has $q_*,w_*$ in a fixed compact subinterval of $(0,\infty)$.
For every such slope, $Q(1,t/s)$ is close to one. The
positive solution for $s$ and then $z_1=sw_*$ lie in a fixed
box, with density also bounded below. This gives a volume
$\gg h|J|$.

A grid of mesh $X^{-\eps/20}$ in $(s,t,z_1)$ makes these
statements applicable to congruence counts. Use all cells
meeting the enlarged region for the upper estimate and all
cells inside the contracted region for the lower estimate,
allowing for the errors of \eqref{eq:chart}. The loss at the
boundaries is $O(X^{1-\eps/20})$ by the same change of
variables. There are $O(X^{3\eps/20})$ cells. Thus, for
each prescribed matrix class modulo $q\le X^{\eps/100}$,
either construction has a count
\begin{equation}\label{eq:perclass}
               \frac{V}{J(q)}+O_{P,\eps}(X^{1-\eps/25}),
\end{equation}
where $V\ge0$ is independent of the class and of $q$.
Here $V\le C_P h|J|+O(X^{1-\eps/20})$ for each upper
construction and $V\ge c_P h|J|-O(X^{1-\eps/20})$ for the
lower one. This follows from \eqref{eq:box} with $\xi=\eps/100$.
The common volume, including the factor $1/\zeta(2)$, permits
a sieve with signed coefficients.

For the lower estimate the number of matrices giving the same
incidence is bounded. Return to the original form and column
order. Two such matrices are related by an integral isometry
of $Q_0$ of determinant one. The first columns divided by
$\sqrt d$ lie in a compact part of $Q_0=1$, even if the
columns were exchanged during the count. If $S$ is the
symmetric matrix of $Q_0$ and $J_0$ is rotation by $\pi/2$,
then every such isometry commutes with $J_0 S$. For $Q_0(x)=1$
the pair $(x,J_0 S x)$ has determinant one. Its matrix and
inverse are bounded on the compact set. Thus the integral
isometries in question are bounded in number.

Take $D_0\ge10$ fixed, including below it all primes
dividing $2A\Delta$. Fix $n_0$ with $P(n_0)\ne0$.
In the squarefree case choose it by \eqref{eq:sf} and the
Chinese remainder theorem to avoid $p^2\mid P(n_0)$ for all
$p\le D_0$. In the lower construction require, before any
change of column order,
\[
                 v\equiv(1,0),\qquad
                 w\equiv(An_0,1)\pmod{q_0}
\]
for a fixed multiple $q_0$ of $2A$ supported on the primes
up to $D_0$. Take its valuations there large enough to fix
the valuations of $e$ to those of $A P(n_0)$. Then
$m\equiv An_0\bmod q_0/2$ and $(d,q_0)=1$. This gives
$A\mid m$ and $d\mid P(m/A)$, with the desired valuations
at the small primes.

\subsect{Choosing one assignment}
For $T>0$ let $\cA(T)$ consist of the squarefree integers
supported on split primes $D_0<p\le\exp T$, including one.
Define
\begin{equation}\label{eq:length}
 \cL(a,\eta)=\operatorname{meas}\bigcup_{b\mid a}(-\log b,\eta-\log b],
 \qquad
 \cD(T,\eta)=\sum_{a\in\cA(T)}\cL(a,\eta)
                                \prod_{p\mid a}\frac{g(p)}2 .
\end{equation}
The union in $\cL$ is the translated or reflected divisor
set used in \cite{Ford,FQ}. The following comparison, in
which the position of the interval has disappeared, will
suffice.

\begin{prop}\label{pr:length}
Under the conditions at the start of this section,
\[
                 N_P(\cI;y,z)\asymp_{P,\eps,D_0}
                               \frac{h}{L^2}\cD(L,\eta).
\]
Under \eqref{eq:sf} the same estimate holds on squarefree values.
\end{prop}

To explain the length, let $a=a_T(n)$ be the product of
the primes of the list occurring to exponent exactly one
in $P(n)$. For an eligible divisor $d$ write $b=(a,d)$ and
$f_0=d/b$. Every $f_0b'$ with $b'\mid a$ still divides $P(n)$.
Order the divisors of $a$ increasingly. For each exterior
divisor $f_0$ keep only the first $b$ with $y<f_0 b\le z$.
This means deleting from
$(\log y-\log b,\log z-\log b]$ all earlier intervals and
testing $\log f_0$ in what remains. Translate by $\log b$
to put the test on $\log d$. The total length over $b$
is exactly $\cL(a,\eta)$, with at most
$O((1+L)\tau(a)^2)$ intervals after subdividing at dyadic
boundaries. For example, for $a=6$ and $z/y=2$ the intervals
for $b=2$ and $b=3$ overlap in length $\log(4/3)$.
Keeping the first choice removes that overlap once.

For an upper bound every $n$ counted has at least one such
choice. For a lower bound we will take $T=\theta L$ for
fixed $\theta>0$ and ensure that the primes of the list
outside $a$ do not divide the value at all. Together with
the fixed valuations just imposed, this leaves at most
$O_{P,\theta,D_0}(1)$ possibilities for $f_0$ since primes
larger than $X^\theta$ occur with bounded total multiplicity.

\section{Moving the interval of divisors}\label{sec:length}

We prove Proposition~\ref{pr:length} and then identify its
right hand side by evaluating it at a different height.

\subsect{Sifting the assignments}
Put $\nu=\eps/10^5$, $T_0=\theta L$ with $\theta<\nu/10$
sufficiently small. For $T\le T_0$, fix $a\in\cA(T)$ and,
optionally, $c\in\cA(2T)$ supported on primes $>\exp T$.
Assume $ac\le X^{\nu+2\theta}$. In the upper construction
of \eqref{eq:perclass}, prescribe the list of primes
$p\parallel de$ up to $\exp T$ and above $D_0$ to be
exactly those of $a$. Prescribe also $p\parallel de$ for
all $p\mid c$ with no allocation specified for these.
These tests agree with those on $P(n)$ for $m=An$.
Use the first assignment of Section~\ref{sec:windows} for $a$.
The resulting upper bound is, up to a constant and additive
errors estimated below,
\begin{equation}\label{eq:siftupper}
   \frac{h}{(1+T)^2}\,\cL(a,\eta)
     \prod_{p\mid a}\frac{g(p)}{2(1-g(p))}
                             \prod_{p\mid c}g(p).
\end{equation}
In the lower construction take $T=T_0$, $c=1$ and exclude
all divisibility at the other primes of the list.
The lower bound for matrices, up to a constant and errors,
is
\begin{equation}\label{eq:siftlower}
     \frac{h}{(1+T_0)^2}\,\cL(a,\eta)\prod_{p\mid a}\frac{g(p)}2 .
\end{equation}
The probability in either exclusion is $4/p+O(p^{-2})$ on
split primes and zero on inert ones by \eqref{eq:local}.
Hence Mertens' theorem in fixed progressions gives the
factor of order $(1+T)^{-2}$ for absence on the full list.
In the lower bound we dropped the reciprocals of the
absence factors at the primes of $a$. The fixed condition
modulo $q_0$ costs a constant. Each assignment has the same
local weight, so the lengths sum as in \eqref{eq:length}.

Here is a direct justification of the sieve at this level.
Group the remaining primes to be sieved in blocks
\[
                     2^{-j-1}T<\log p\le2^{-j}T,
                                  \qquad j\ge0 .
\]
In each block the sum of local exclusion probabilities
is bounded by $C_P$ and the product of the absence
probabilities is bounded below by $c_P>0$. Use Bonferroni
polynomials $U_j,L_j$ for absence up to orders $2(s+j)$
and $2(s+j)+1$, respectively, for a large fixed integer $s$.
The product of the $U_j$ is a majorant. A minorant is
\[
                 \prod_j U_j-\sum_i(U_i-L_i)\prod_{j\ne i}U_j
\]
by telescoping with the true absence indicators, which lie
between zero and $U_j$. Under independence the expectation
of $U_j-L_j$ is at most $C_P^{2(s+j)+1}/(2(s+j)+1)!$.
Choose $s$ so that the sum of these bounds divided by $c_P$
is less than $1/4$. The expectations of the two polynomials
are then both comparable to the true probability, by
multiplication over the blocks.

Each expanded term uses additional primes of product at most
$\exp(C_s T)$ with $C_s=\sum_{j\ge0}(2(s+j)+1)2^{-j}$.
Take $C_s\theta\le\nu$. Including the squares of all primes
used and the fixed congruence, the modulus is
$\ll X^{2(2\nu+2\theta)}\le X^{\eps/500}$ for large $X$.
Apply \eqref{eq:perclass} to the grids chosen before
expansion. This permits evaluation of the polynomials under
independence in the main term, followed by the bounds on $V$.
The errors, including those from boundaries, sum to
$O(X^{1-\eps/32+o(1)})$ even if we sum over all classes of
each modulus, since $J(q)\le q^3$. For each modulus the
number of ways to allocate its primes to the prescriptions
and sieve terms is $X^{o(1)}$ by the divisor bound. The same
holds for the intervals, the indices of the telescoping sum
and the $O(\log L)$ choices of $T$ below. The error is
$o(h\eta/L^2)$ and $\cD(L,\eta)\ge\eta$.

\subsect{Summing the lower bound}
For nonnegative local weights $w(p)$ write $\cD_w$ for
\eqref{eq:length} with $g(p)/2$ replaced by $w(p)$.
For $u(p)\ge0$, expansion and
$\cL(ab,\eta)\le 2^{\omega(b)}\cL(a,\eta)$ for coprime
squarefree factors give
\begin{equation}\label{eq:incweight}
    \cD_{w+u}(T,\eta)\le\cD_w(T,\eta)\prod_p(1+2u(p)),
\end{equation}
with the product over the list. Thus the weights for $a$
in \eqref{eq:siftupper} and \eqref{eq:siftlower} give
comparable sums. Also $\cD(T_0,\eta)\asymp_\theta\cD(L,\eta)$,
since the additional primes have bounded reciprocal sum.

In \eqref{eq:siftlower} the part of $\cD(T_0,\eta)$ lost
by restricting to $a\le X^\nu$ is at most
\[
       \frac1{\nu L}\sum_{p}g(p)\log p\ \cD(T_0,\eta)
                    \ll_P\frac{\theta}{\nu}\cD(T_0,\eta).
\]
Indeed use $\log a/(\nu L)$ on the tail, then remove each
prime at cost at most two on the length. Choose $\theta$
small enough to lose at most half the mass. Bounded
multiplicity of matrices per incidence and of exterior
divisors per argument now gives the lower bound.

\subsect{When the product of small primes is too large}
If $a_{T_0}(n)\le X^\nu$, sum \eqref{eq:siftupper} with
$c=1$ and use \eqref{eq:incweight}. Otherwise halve the height
until $T=T_0/2^i$, $i\ge1$, satisfies
\[
                      a=a_T(n)\le X^\nu<a_{2T}(n).
\]
We can stop by the time $T<\log D_0$. Multiplying $a$
successively by primes of the next block until the first
crossing supplies $c$ with $X^\nu<ac\le X^{\nu+2\theta}$.
The exterior divisor may contain any of these primes.

For the crossing insert $\exp(-\nu L/T)(ac)^{1/T}$
as a majorant in \eqref{eq:siftupper}. The sum over $c$,
after extracting the common factors, costs at most
$\prod_{T<\log p\le2T}(1+\ee^2 g(p))\ll_P1$, on the split
primes of the block. The extra weights on $a$ also cost
a constant, by \eqref{eq:incweight} and
\[
       \sum_{\log p\le T}\frac{p^{1/T}-1}p
         \ll T^{-1}\sum_{\log p\le T}\frac{\log p}p\ll1 .
\]
Consequently the sum of the exceptional main terms is
\[
    \ll h\cD(L,\eta)\sum_{i\ge1}
          \frac{\exp(-\nu 2^i/\theta)}{(1+T_0/2^i)^2}
                  \ll_{\nu,\theta}\frac{h}{L^2}\cD(L,\eta).
\]
All error bounds apply to the original restricted sums
before the majorant was used.

\begin{lem}\label{lem:squaretail}
For fixed $0<\delta_0<1/4$ and $n\asymp X$, a prime
$p>X^{\delta_0}$ with $p^2\mid P(n)$ occurs for at most
$O_P(X^{1-\delta_0}+X^{2/3}\log X)$ arguments.
\end{lem}
\begin{proof}
Up to $X^{2/3}$ sum $O(X/p^2+1)$ by simple roots. Above
this point write $P(n)=l p^2$ with $l\ll_P X^{2/3}$, giving
\[
                       (2An+B)^2-4Alp^2=\Delta .
\]
There are $O_P(\log X)$ solutions for each $l$. If $Al$
is square, factor the difference of squares. Otherwise
write $Al=d v^2$ with $d>1$ squarefree. The algebraic integer
$2An+B+2vp\sqrt d$ has norm $\Delta$ and both embeddings
are $O_P(X)$ and $\gg_P1/X$ in absolute value. Its ideal
divides $(\Delta)$, with $O_P(1)$ possibilities uniformly
in $d$ by prime ideal factorisation. The generators for
one ideal differ by units. The logarithms of their absolute
values, ignoring repetitions from signs, have an absolute
positive spacing since any real quadratic unit of absolute
value above one has absolute value at least $(1+\sqrt5)/2$
by its trace and norm. This proves the claim.
\end{proof}

\subsect{Completing the squarefree restriction}
In the lower estimate all squares up to $X^\theta$ in prime
base have already been excluded. For
$X^\theta<p\le X^{\eps/1000}$ apply \eqref{eq:perclass} to
the full divisor window in dyadic pieces, imposing only
$p^2\mid de$. The probability is $O(p^{-2})$ by
\eqref{eq:local} and $p^2\le X^{\eps/500}$. This costs
$O(h\eta X^{-\theta}+X^{1-\eps/32+o(1)})$.
For larger primes use Lemma~\ref{lem:squaretail}.
Both costs are $o(h\eta/L^2)$. This proves
Proposition~\ref{pr:length}.

\begin{proof}[Proof of Theorem~\ref{th:unsigned}]
First let $L^{-1}\le\eta\le L$. Apply
Proposition~\ref{pr:length} at height $X$, then at $X^5$
with the monic polynomial $F=G_1$, the interval $(X^5/2,X^5]$
and the divisor window $(X,X\exp\eta]$. The latter application
may use $\eps=1/10$ and the unrestricted count. The sums
$\cD$ use the same split primes and weights, with a common
$D_0$, and are comparable by \eqref{eq:incweight}. Thus
\[
 \frac{N_P(\cI;y,z)}h\asymp \frac{\cD(L,\eta)}{L^2}
   \asymp \frac{H_F(X^5,X,X\exp\eta)-H_F(X^5/2,X,X\exp\eta)}{X^5}.
\]
Theorem~1 of \cite{FQ}, with its $\delta=1/2$ and $C=2$,
makes the last expression comparable to
$H_0(X^5,X,X\exp\eta)/X^5$. By \cite[Corollary~1]{Ford}
we may restore $y,z$, since the logarithms of the two lower
endpoints are comparable, as are the logarithms of $X^5$
divided by the two upper endpoints. The log widths agree
and both ordinary widths exceed one.

When $\eta>L$, use the lower bound at $\eta=L$ by monotonicity
of $\cD$ and the trivial upper bound for the count. The
ordinary frequency at width $L$ in the reference window
is of order one by \cite[Theorem~1(v)]{Ford}. Inside the
given window one may likewise take a subinterval of log
width $L$.

When $\eta<L^{-1}$, the ratio $\cL(a,\eta)/\eta$ is
nonincreasing as $\eta$ increases. Indeed the length is
$\eta$ plus the sum of consecutive gaps of the ordered
points $-\log b$, $b\mid a$, each truncated at $\eta$.
At $\eta=L^{-1}$ the ordinary frequency is of order $L^{-1}$
by the same theorem of Ford. Hence $\cD(L,\eta)\gg\eta L^2$
at smaller widths. Conversely $\cL(a,\eta)\le\eta 2^{\omega(a)}$
and $\prod_p(1+g(p))\ll L^2$ on the list. This gives
$\cD(L,\eta)\asymp\eta L^2$. The ordinary frequency is also
of order $\eta$ by Ford, since $z-y\ge1$ and
$\eta\le(\log y)^{1-\log 4}$ for large $X$.

For $H_P$ use $(X/2,X]$ for the lower bound. For the upper
bound sum over $(U/2,U]$ with $U=X/2^j\ge X^{1-\eps/8}$.
Proposition~\ref{pr:length} applies with margin $\eps/2$,
since $z\le U^{2-\eps/2}$ and $\eta\ge U^{-\eps/20000}$.
The sums $\cD$ are comparable. The remaining arguments
are negligible even against $X\eta/L^2$. This proves
\eqref{eq:unsigned}.
\end{proof}

\section{How four arguments arise}\label{sec:plan}

We turn to the sign problem. Let $f$ be a completely
multiplicative function with values in $\{\pm1\}$. In
the application to M\"obius we take $f=\lambda$ and
ensure squarefreeness separately.

\subsect{Making a common factor}
Suppose $h,n,d,e$ are positive integers with
\begin{equation}\label{eq:start}
           G_h(n)=de,\qquad (de,h)=1,\qquad f(de)=-1.
\end{equation}
For two positive integers $c,t$ take
\begin{equation}\label{eq:basic}
 \begin{split}
       m_1&=(td+cn)/h,\qquad m_2=(ce+tn)/h,\\
       F&=(t^2d+c^2e+ct(2n+hB))/h^2 .
 \end{split}
\end{equation}
If $m_1$ is integral, so are $m_2,F$. Indeed
$d m_2=n m_1+c(Bn+hAC)$ and
\begin{equation}\label{eq:two}
                    G_c(m_1)=dF,\qquad G_t(m_2)=eF .
\end{equation}
In the notation of \eqref{eq:columns}, $h^2F=Q(tv+cw)$.
Put $c_1=c,c_2=t,d_1=d,d_2=e$.
For each $i=1,2$ redistribute factors using a positive
rational $s_i$ for which
\begin{equation}\label{eq:redistribute}
                D_i=s_i d_i,\qquad E_i=F/s_i
\end{equation}
are integers. These are separate redistributions. A prime
of $F$ can be used in both. Put
\begin{equation}\label{eq:terminal}
 y_i=\frac{m_i-D_i}{A c_i},\quad
 y'_i=\frac{E_i-m_i-c_i B}{A c_i},\quad
            r_i=\frac{D_i+E_i-2m_i-c_i B}{A c_i^2}.
\end{equation}
Expansion using $D_i E_i=G_{c_i}(m_i)$ gives
\begin{equation}\label{eq:common}
        P(y_i)=D_i r_i,\qquad P(y'_i)=E_i r_i,\qquad
                                      y'_i-y_i=c_i r_i .
\end{equation}
When all the quantities are positive integers, the signs obey
\begin{equation}\label{eq:four}
       \prod_{i=1}^2 f(P(y_i))f(P(y'_i))= f(dF)f(eF)= -1 .
\end{equation}
The example of Section~\ref{sec:values} has $h=1$, $c=2$,
$t=3$ and $s_1=13/5,s_2=37/29$.

\subsect{Integral arguments}
For the general construction let $M$ be a fixed multiple
of $4A|\Delta|$, specified in Section~\ref{sec:places}.
Assume
\[
  M^2\mid h,\qquad n,d,e\equiv1\bmod M,\qquad
  c=M c_0,\quad t=M t_0,\quad (c_0,t_0)=(c_0t_0,h)=1 .
\]
Require
\begin{equation}\label{eq:initialclass}
                    t_0d+c_0n\equiv h/M\bmod h .
\end{equation}
Then $m_1\equiv1\bmod M$, so $m_2,F\equiv1\bmod M$
as well. Write $c_{10}=c_0,c_{20}=t_0$.
Take $s_i$ units at all primes of $hct$ satisfying
\begin{equation}\label{eq:lift}
     s_i\equiv m_i/d_i\bmod AM,\qquad
                    h s_i\equiv c_{3-i}\bmod c_{i0}.
\end{equation}
At primes of $M$ we have $D_i\equiv m_i$ modulo the
corresponding part of $A c_i$, so $y_i$ is integral
there and $r_i$ is integral by $P(y_i)=D_i r_i$.

At primes of $c_{i0}$ the factor $d_i$ need not be a unit.
We chose the second congruence of \eqref{eq:lift} to handle
these as well. Write
\begin{equation}\label{eq:wi}
  w_i=(h s_i-c_{3-i})/c_i,\qquad
  A y_i=(n-w_i d_i)/h .
\end{equation}
Then
\begin{equation}\label{eq:rational}
             A h^2 s_i r_i=w_i^2 d_i+d_{3-i}-w_i(2n+hB).
\end{equation}
Here $w_i$ is integral at the primes in question and
$h s_i$ is a unit. This proves integrality of $y_i,r_i$
and \eqref{eq:common} gives it for $y'_i$.

\subsect{The sizes and the return count}
Use
\begin{equation}\label{eq:scales}
    \beta=3/10,\quad H=L^\beta,\quad Y=HX,\quad
      h\asymp H,\quad n,d,e\asymp Y,\quad K\le c,t<2K ,
\end{equation}
where $K$ ranges over the dyadic scales of
Section~\ref{sec:values}. The exponents in these choices
will be justified in Section~\ref{sec:count}.
We have $m_i\asymp KX$ and $F\asymp K^2X/H$.
We will restrict $s_i H/c_i$ to fixed intervals within
$(0,\infty)$ so that $D_i/m_i$ stays in a compact
subinterval of $(0,1)$ for both $i$. For example, intervals
of sufficiently small positive numbers give $D_i<m_i/3$
with $D_i\asymp KX$. More generally a compact subinterval
as above gives
\[
  D_i,E_i\asymp KX,\qquad y_i,y'_i\asymp X,\qquad r_i\asymp X/K .
\]
Indeed $E_i/m_i=(m_i/D_i)(1+O_P(1/X))$ and
$D_i/m_i+m_i/D_i-2$ is bounded below.
We will first prove the sign bound within fixed size
ranges. In Section~\ref{sec:last} we adjust the intervals
so that all four arguments lie where desired.

For the return count suppose we know one output
$P(y)=d_*r$ from the first pair and its position in that
pair. Thus $r=r_1$ and $d_*=D_1$ or $E_1$. For any $c$
the other factor of $G_c(m_1)$ is
\begin{equation}\label{eq:missing}
                 d_*+Ac^2r\pm c(2Ay+B),
\end{equation}
with the plus sign when $d_*=D_1$. Thus $D_1,E_1,m_1$
are recovered. A redistribution in reverse specifies
$s_1$, hence $d,F$. For any $h$ there are only $O_M(1)$
choices of $t$ by \eqref{eq:lift}, and then
\begin{equation}\label{eq:recover}
     n=(h m_1-td)/c,\qquad
     e=(h^2 F+t^2d-th(2m_1+cB))/c^2 .
\end{equation}

Going forwards, \eqref{eq:initialclass} will give
about $K^2/H$ choices before the two congruences on
$s_i$, each costing order $1/K$. Counting backwards
we have order $KH$ choices of $c,h$ and only the
congruence on $s_2$ remains to be paid for. Neither
count loses a power of $K$. We will use one large prime
per branch to pay for a congruence. Going forwards these
will both be primes of $F$. When counting backwards $F$
is already known, and we will use a prime of $e$.

Sections~\ref{sec:places}--\ref{sec:pairs} produce
\eqref{eq:start}. Sections~\ref{sec:choices}--\ref{sec:count}
specify the exchanges of primes and the two estimates that
suffice. Sections~\ref{sec:local} and \ref{sec:shift} give
the local estimates for the moments. We then prove the
forward and reverse bounds in Sections~\ref{sec:cells}
and \ref{sec:first}.

\section{A sign on the principal ray class}\label{sec:places}

We now construct the initial incidences of negative sign.
The arithmetic obstruction can be described before the
analytic argument.

Let $\OO$ be the ring of integers of $\field$,
$m_0=[\OO:\Z[\alpha]]$. Take an integral basis $1,\xi$
with $\alpha=r_0+m_0\xi$, $r_0\in\Z$. Fix
\[
             M=4\cdot3\cdot5\cdot7 A|\Delta|m_0,\qquad q_*=m_0 M^2 .
\]
Use the ray class group $G$ modulo $q_*\OO$ with all real
places included. A generator for the principal ray class
is required to be congruent to one modulo $q_*\OO$ and
totally positive in the real case. For integral ideals
such a generator is primitive when its coordinates in
the integral basis are coprime. This is equivalent to
indivisibility of the ideal by any integer ideal $(m)$
with $m>1$.

\begin{prop}\label{pr:places}
Exactly one of the following holds for a completely
multiplicative sign $f$.
\begin{enumerate}
\item There is a primitive generator $w$ as above with
$f(\NN w)=-1$ and $\NN w$ a product of at most three
distinct rational primes.
\item There is a homomorphism $\xi_0:G\to\{\pm1\}$
with $f(\NN\rp)=\xi_0([\rp])$ for all prime ideals
above split primes outside $q_*$. In this case each
sign attained by $f(P(n))$ for some $n\ge n_*$ persists
on an arithmetic progression beyond $n_*$. If attained
there on a squarefree value, it persists on a set of
squarefree values of positive lower density in that progression.
\end{enumerate}
\end{prop}
\begin{proof}
A primitive generator congruent to one is supported on
prime ideals above split primes outside $q_*$, since inert
primes would divide its content and ramified primes divide
$q_*$. Thus the second condition excludes the first.

Suppose the first fails. Each ray class contains infinitely
many prime ideals of split prime norm by the prime ideal
theorem in ray classes. Given two such primes of the same
class take a third of the inverse class with norm distinct
from both. Multiplying each of the first two by this third
prime gives primitive principal ray ideals with positive
signs. Hence the first two signs agree. The sign defines
a function on classes, equal on inverse classes. Taking
prime ideals of classes $D,E,(DE)^{-1}$ with three distinct
prime norms shows that the function is a homomorphism.

Fix $n_0\ge n_*$ and $z_0=An_0+\alpha$.
Choose an integer $r$ supported on primes dividing $q_*$
with $v_{\rp}(Ar)\ge v_{\rp}(q_*)+v_{\rp}(z_0)$
for every $\rp\mid q_*$. For $n\ge n_*$ congruent to
$n_0$ modulo $r$, the quotient $(An+\alpha)/z_0$ is
congruent to one at the ray modulus and has the required
positivity. The valuations at $\rp\mid q_*$ agree and
the parts of the ideals prime to $q_*$ are in the same
ray class. The content of $An+\alpha$ divides $m_0$,
so there are no inert prime factors outside $q_*$.
This preserves $f(A)f(P(n))$ and hence $f(P(n))$.

If $P(n_0)$ is squarefree, no fixed prime square divides
all values on this progression. Up to any fixed prime
cutoff the Chinese remainder theorem gives a proportion
bounded below independently of the cutoff, as the losses
at good primes outside $r$ are at most $2/p^2$.
For primes beyond the cutoff up to $X^{2/3}$ sum the
simple root bound, and for larger primes use
Lemma~\ref{lem:squaretail}. This proves the last assertion.
\end{proof}

For $f=\lambda$ a prime of split prime norm in the principal
ray class supplies $w$. We will prove \eqref{eq:sign} for
every $f$ in the first case, uniformly for the same $w$,
also on squarefree values under \eqref{eq:sf}. Thus
Proposition~\ref{pr:places} will give both remaining
theorems. We use $W=\NN w$.

\section{Short sectors with a fixed ray condition}\label{sec:sectors}

Let $\HH$ be the nonzero integral ideals in the principal ray
class of Section~\ref{sec:places} and $\HHp$ its primitive
members. For an allowed generator $\alpha_1$ use
\[
  t(\alpha_1)=\arg\alpha_1\quad\text{or}\quad
        \tfrac12\log(\alpha_1/\overline{\alpha_1})
\]
in the imaginary and real case respectively. Divide by the
period $P_*$ of the allowed units to get
$\theta(\ra)\in\R/\Z$ for $\ra=(\alpha_1)\in\HH$.
The period is $2\pi$ in the imaginary case since $q_*\ge4$.
In the real case use the logarithm of the generator greater
than one of the totally positive units congruent to one.
Choose representatives in a fixed period.

A profile specifies which of finitely many fixed rational
prime powers divide an ideal norm. For its indicator $b(\ra)$ put
\[
       S_j=\sum_{\substack{\ra\in\HHp\\ Z\le\NN\ra<2Z}}
          b(\ra) f(\NN\ra)\psi_j(\ra),\qquad
                  \psi_j(\ra)=\exp(2\pi i j\theta(\ra)).
\]
Write $A(x)$ for the sum at $j=0$ restricted to
$\theta(\ra)\in[x,x+h/Z)$ on the circle.

\begin{lem}\label{lem:angular}
Uniformly in the completely multiplicative sign $f$,
for $(\log Z)^{1/100}\le h\le Z$,
\[
           \int_0^1\left|\frac{A(x)}h-\frac{S_0}{Z}\right|^2
                      \dd x=o(1).
\]
The ray modulus and the finite set of primes in the profile
are fixed.
\end{lem}

We explain the changes to the proof of
\cite[Theorem~3.1, Sections~5--8]{Farey}. The longer
period and the restriction on the generator affect the
angular estimates and the grouping of nonprimitive products.
The growth assumed here allows just two preliminary prime
ranges. The approach uses the separation into prime ranges
of Matom\"aki and Radziwi\l\l\ \cite{MR}. For the method on
Gaussian directions see also J\"arviniemi and Ter\"av\"ainen
\cite{JT}.

\begin{proof}
Write $\cP$ for the prime ideals of split prime norm in
$\HH$. Constants may depend on the fixed data.
We first record the three estimates of \cite[Section~5]{Farey}
in the present setting.

\begin{enumerate}
\item For coefficients supported on $\HHp$ up to norm $V$,
\begin{equation}\label{eq:ls}
 \sum_{|j|\le U}\left|\sum_{\ra}a_\ra\psi_j(\ra)\right|^2
                        \ll (U+V)\sum_\ra|a_\ra|^2 .
\end{equation}
Indeed nearby representatives, lifting across the boundary
by an allowed unit, have nonzero integral determinant if
they are distinct. Their coordinates are $O(\sqrt V)$ and
the determinant is $O(V)$ times their angular distance.
Thus the spacing is $\gg1/V$ and the additive large sieve
\cite{MV} applies. For the bound with an implicit constant,
by duality it is enough to sum $|T(\theta)|^2$ at these
points for $T$ a trigonometric polynomial of degree $U$.
On a disjoint interval of length $\delta\asymp 1/V$ about
each point bound this square by its mean there plus the
integral of $2|TT'|$. Summation, Cauchy--Schwarz and
$\|T'\|_2\le2\pi U\|T\|_2$ give the required estimate. For nonprimitive products divide the
coordinates by their positive content and group coefficients
on each resulting ray. The primitive vector need not be
congruent to one. Use all such vectors in the long period,
identified under allowed units. The same spacing holds and
each primitive ideal gives boundedly many rays, by the
finite index for the units.

\item For $Z^{9/10}\le V\le Z$, coefficients on all of $\HH$
with norms in $[V,2V)$, and any set $\cT\subset[-Z,Z]\cap\Z$
of size $\le Z^{\eta_1}$ for some fixed $\eta_1>0$, one has
\begin{equation}\label{eq:sparse}
  \sum_{j\in\cT}\left|\sum_\ra a_\ra\psi_j(\ra)\right|^2
                        \ll V\sum_\ra|a_\ra|^2 .
\end{equation}
In the proof of \cite[Lemma~5.2]{Farey} the Gram matrix
now counts generators $x+y\xi\equiv1\bmod q_*\OO$ in the
long period. For nonzero frequency differences $j$ up to
$V^{1/4}$, comparing squares of side $q_*$ to the integral
over that period costs $O((1+|j|)\sqrt V)$. The integral
vanishes by the constant Jacobian in norm and angle.
Above $V^{1/4}$ use lines $x=1+q_*l$ with $y$ fixed.
The third derivative in $l$ gains just a fixed factor $q_*^3$.
Indeed for $\gamma=x+y\xi$, three differentiations
of the angular coordinate in $x$ give a constant times
$\Im(\gamma^{-3})$ or $\gamma^{-3}-\bar\gamma^{-3}$.
Up to fixed factors the absolute value for the phase is
$|j|V^{-3/2}$ times $|\sin(3t)|$ or $|\sinh(3t)|$.
Remove the part where the latter factor is $\le V^{-1/16}$,
of size $O(V^{15/16}+\sqrt V)$ by area and perimeter.
On each remaining dyadic range the derivative has magnitude
comparable to $\Lambda_1$ with
$V^{-3/2+3/16}\ll\Lambda_1\ll V^{10/9-3/2}$.
The third derivative estimate on each of boundedly many
pieces per line gives
$O(V^{1/2}\Lambda_1^{1/6}+V^{1/4}\Lambda_1^{-1/6})$.
For this estimate on an interval of length $N\ll\sqrt V$,
difference up to $H_1=\lfloor\Lambda_1^{-1/3}\rfloor$,
using the trivial bound if $N<H_1$. The second derivative
of the difference at shift $t_1$ has absolute value
$\asymp t_1\Lambda_1$ by the constant sign of the third
derivative. Hence the second derivative test in van der
Corput's inequality bounds the square of the sum by
\[
  \ll N^2/H_1+N^2(H_1\Lambda_1)^{1/2}
                            +N(H_1\Lambda_1)^{-1/2}.
\]
This gives the estimate, with both terms saving a power
against $V^{1/2}$. There are $O(\sqrt V)$ lines and
$O(\log V)$ ranges. Thus the off-diagonal entries are $O(V^{1-c})$ for some
$c>0$. The row sum bound gives \eqref{eq:sparse} for
$\eta_1<9c/10$.

\item For fixed $\eta_2>0$, $Z^{\eta_2}\le D\le Z$,
$D<D'\le2D$, $1\le |j|\le2Z$, one has
\begin{equation}\label{eq:primes}
          \sum_{\substack{\rp\in\cP\\D\le\NN\rp<D'}}
                \psi_j(\rp)\ll_{N,\eta_2}D(\log Z)^{-N}
\end{equation}
for every $N>0$. Extend $\psi_1$ from the principal ray
subgroup to fractional ideals prime to $q_*$ by adjoining
generators of the finite quotient and taking roots in the
circle. This is a Hecke character by its prescribed action
on generators congruent to one with the required signs.
Its $j$th power twisted by any ray class character has
bounded finite conductor and nonzero angular type of size
$O(|j|)$, with no component in the norm direction.
Averaging these twists restricts to the principal ray class.
Coleman's zero-free region \cite[Theorem~2]{Coleman}, as
stated in \cite[Theorem~2.5]{KOP}, gives a zero-free strip
$\Re s\ge1-c(\log Z)^{-3/4}$ up to height $Z^5$.
The exceptional real character requires zero angular type.
For negative heights apply the result to the conjugate
character. For bounded parameters use nonvanishing on the line one.
Thus the argument of \cite[Lemma~5.3]{Farey} applies with
fixed finite conductor. Smooth the ends on scale
$D(\log Z)^{-B_1}$ for large $B_1$, then move the logarithmic
derivative to $1-(\log Z)^{-7/8}$ up to height $Z^4$.
The logarithmic derivative is bounded there by a fixed
power of $\log Z$ by Borel--Carath\'eodory and Cauchy's
estimate in the zero-free strip. The gain
$\exp(-\eta_2(\log Z)^{1/8})$ absorbs these powers.
The end intervals and removal of prime powers cost
$O((D(\log Z)^{-B_1}+\sqrt D\log Z)\log Z)$.
We also use the prime ideal theorem in fixed ray classes
for counts in intervals of fixed ratios.
\end{enumerate}

\subsect{Removing a prime}
Take a range $B_1\le\log\NN\rp<B_2\le(\log Z)/10$
in $\cP$, above all primes in the profile. Write $M_1$ for
its sum of reciprocal norms and $w_1(\ra)$ for its number of
distinct prime divisors of $\ra$. Suppose $M_1\ge1$.
Cut into intervals $[D,\exp(\delta_1)D)$ in norm, shortening
the last if necessary, with $\delta_1\le1/4$. Let $P_D(j)$
sum $f(\NN\rp)\psi_j(\rp)$ over the primes in an interval
and put
\[
 R_D(j)=\sum_{\substack{\rr\in\HHp\\Z/D\le\NN\rr<2Z/D}}
   \frac{b(\rr)f(\NN\rr)\psi_j(\rr)}{1+w_1(\rr)} .
\]
Then the removal and power estimates of \cite[Lemmas~6.1
and 6.2]{Farey} take the form
\begin{align}
  \sum_{|j|\le Z}\left|S_j-\sum_D P_D(j)R_D(j)\right|^2
       &\ll Z^2(M_1^{-1}+\delta_1+B_1^{-1}+Z^{-1/5}),
                                                    \label{eq:remove}\\
  \sum_{|j|\le Z}|P_{D_0}(j)^l R(j)|^2
       &\ll U^2\exp(C l\log(2l))(1+l\log(2D_0))^2.   \label{eq:power}
\end{align}
In \eqref{eq:power} $R$ has coefficients of modulus at most
one on $\HHp$ up to norm $V$, $l\ge1$ is integral and
$U=D_0^l V\ge Z$.

For \eqref{eq:remove}, removing a prime of the principal
ray class preserves this class and the profile. For a
primitive ideal without repeated factors from the range
the weights of the different removals sum to one if there
is a prime to remove, and with repetitions they sum to at
most one. The repeated-prime error is $O(Z\exp(-B_1))$
ideals. Moving the endpoints costs $O(Z\delta_1+\sqrt Z)$
ideals, and the number missing the range is
$O(Z/M_1+Z^{4/5})$ by the second moment of $w_1-M_1$ over
all integral ideals. For this last calculation count multiples
of $\rd$ by $r_{\field}Z/\NN\rd+O(\sqrt{Z/\NN\rd})$ up to
norm $Z$, with $r_{\field}$ the residue of the Dedekind zeta
function, and likewise up to $3Z$. The counting formula follows
from the hyperbola method for the convolution of $1$ with
$\chi$. Apply \eqref{eq:ls} to the primitive errors.
The only obstruction to primitivity of $\rp\rr$ for a
primitive cofactor is $\overline\rp\mid\rr$.
The product then has content $p=\NN\rp$ and a primitive
quotient. Grouping by the reduced rays described above,
the sum of squared coefficients of these errors is
\[
            \ll Z\sum_{p,p'\ge\exp B_1}
                         \max(p,p')^{-2}\ll Z/B_1
\]
where the sum is over rational primes, by Chebyshev's bound
on dyadic ranges. This gives \eqref{eq:remove}.

For \eqref{eq:power}, write a product of the $l$ primes as
$\rb$ and $\rb\rr=(m)\rv$ with $\rv$ primitive.
Multiplication by $\overline{\rb}$ shows that
$m\mid\NN\rb$. The number of ordered removals from the
product is at most $(C l+\omega_0(\rv))^l$, where $\omega_0$
counts distinct prime ideal divisors in the chosen interval.
Indeed the prime factors of $(m)$ in this range are
$O(l)$ in number by the size of $m$.
Summed over all integral ideals of norm at most $U_0$,
$\exp(\omega_0)$ has sum $O(U_0)$ by expansion and the
bounded sum of reciprocal prime norms in the interval.
Hence the squared bound for ordered removals has sum
$\ll U_0(C l)^{2l}$ by the exponential series.
Use Cauchy--Schwarz on the contents $m\le(2D_0)^l$ of a ray,
with weights $1/m$, and the last bound at $U_0=2^lU/m^2$.
The sum of squared grouped coefficients is
$\ll 2^l U(C l)^{2l}(1+l\log(2D_0))^2$, even with the
longer period. Applying \eqref{eq:ls} proves \eqref{eq:power}.

\subsect{Two preliminary ranges}
Let $l_0=\log\log Z$. Use successively the two intervals in
log norm
\[
     [l_0^{1/3},l_0^{2/3}),\qquad [l_0^2,l_0^4)
\]
with $\delta_1=1/l_0$. Both reciprocal sums tend to infinity.
For $1\le |j|\le Z/(\log Z)^{1/200}$ assign $j$ to the first
range $i=1,2$ on which
$|P_D(j)|\le D^{1-i a_0}$ for every interval $D$, with
$a_0>0$ small and fixed. By \eqref{eq:remove} the squared
errors sum to $o(Z^2)$. In the first range
$D\le(\log Z)^{1/200}$ for large $Z$. Thus \eqref{eq:ls}
gives $\sum |R_D(j)|^2\ll (Z/D)^2$ over these frequencies.
The saving $D^{-a_0}$ absorbs the polynomial number in
$l_0$ of intervals.

For the second range take an interval $D_0$ failing the
first test and $l=\lceil\log D/\log D_0\rceil$. Use
\[
 |P_D(j)R_D(j)|\le
   D^{1-2a_0}D_0^{-l(1-a_0)}|P_{D_0}(j)^l R_D(j)|.
\]
By \eqref{eq:power} with $V=2Z/D$ the squared sum divided
by $Z^2$ for these choices is
\[
    \ll\exp\{-2a_0\log D+2a_0\log D_0+
                       O(l\log(2l)+\log l_0)\}.
\]
Here $l\log(2l)=o(\log D)$ uniformly.
Summation over $D,D_0$ with Cauchy--Schwarz still gives $o(1)$.
A remaining frequency fails some test in the second range.
Use \eqref{eq:power} with $R=1$, $V=1$,
$l=\lceil\log Z/\log D\rceil$ for this interval.
Since $l\log(2l)=o(\log Z)$ the number of remaining
frequencies is $\le Z^{4a_0+o(1)}$. Take $4a_0<\eta_1$.

\subsect{The remaining frequencies}
On this sparse set $\cT$ use \eqref{eq:remove} with
$B_1=\eta_2\log Z$, $B_2=(\log Z)/10$ for small fixed
$\eta_2>0$, with equal log lengths between $\delta_1/2$
and $\delta_1$ for small fixed $\delta_1$. For each interval
put $V=Z/D$, $r_j=R_D(j)/V$. We have
\[
           \sum_{j\in\cT}|r_j|^2\ll1,\qquad
                  \max_{j\in\cT}|r_j|=o(1).
\]
The first bound is \eqref{eq:sparse}. For the second we
include the prime insertion argument from
\cite[Lemma~7.1]{Farey} to specify the invariance required
of the profile.

For fixed large $l$ choose $l$ disjoint log norm intervals
$[s_i\log Z,t_i\log Z)$ with
$0<s_i<t_i<\min(\eta_2,1/(20l))$, each having sum of
reciprocal norms $M_i$ in $\cP$ at least a large fixed
$M_2$. This is possible by taking $t_i/s_i$ sufficiently
large. Let $w_i'$ count distinct divisors in each range.
Insert $\prod_i w_i'(\rr)/M_i$ in $R_D$. The relative cost
after division by $V$ is
$O(((1+1/M_2)^l-1)^{1/2})+o(1)$ by Cauchy--Schwarz.
Indeed over all ideals up to norm $2V$ the two moments of
this product agree to $o(V)$ with the independent
divisibility model times $2r_{\field}V$, by the same count
of multiples. There are $O_l(Z^{1/10})$ tuples in the
second moment and each error is $O(\sqrt V)$.

Remove one chosen prime in each range. Neither the profile
nor the denominator $1+w_1$ in $R_D$ changes, as the
inserted primes are above the fixed profile and below
$Z^{\eta_2}$. The cofactor remains primitive in $\HH$.
Dropping the exclusions of conjugate factors on reinsertion
costs $o(V)$, by the count of multiples and the power
lower bound on the inserted norms. Cut the inserted ranges
into intervals of log length between $\delta_2/2$ and
$\delta_2$ with $0<\delta_2<1/(2l)$ fixed. Replacing the
product of the inserted norms by the product of left
endpoints in the cofactor bounds costs $O(l\delta_2 V)+o(V)$,
by the same ideal count and the upper bound $Z^{1/20}$ for
the product. The sums have separated. In any inserted
interval with $N$ primes, rotate the prime sum to the real
axis by a unit scalar $\zeta$. Reality of $f$ gives
\[
 \left|\sum_\rp f(\NN\rp)\psi_j(\rp)\right|^2
       \le N\sum_\rp(\Re(\zeta\psi_j(\rp)))^2
       \le \frac N2\left(N+\left|\sum_\rp\psi_{2j}(\rp)\right|\right).
\]
By \eqref{eq:primes} and the prime ideal theorem, the
modulus is at most $3N/4$ for large $Z$. Use the trivial
cofactor bound and sum reciprocal left endpoints, costing
at most $\exp(\delta_2)M_i$ per range. The resulting bound
after normalisation is $O(\exp(l\delta_2)(3/4)^l)$.
Take $l$ large, then $M_2$ large and $\delta_2$ small,
then $Z$ large. This proves the asserted maximum.

For each of the intervals defining $P_D$ let $N$ be its
prime count. The unit vectors
$u_j=(\psi_j(\rp)/\sqrt N)_\rp$ have pairwise inner
products $o(1)$ uniformly by \eqref{eq:primes} at the
differences of the indices. Thus
\[
 \left\|\sum_{j\in\cT}x_j r_j u_j\right\|_2^2
   \le \max_j|r_j|^2\sum_j|x_j|^2+
             o(1)\left(\sum_j|x_j r_j|\right)^2
   =o(1)\sum_j|x_j|^2 .
\]
Test the dual bound on $(f(\NN\rp)/\sqrt N)_\rp$ to get
$\sum_{\cT}|P_D(j)R_D(j)|^2=o((NV)^2)$.
The sum of $NV$ over intervals is $O_{\eta_2}(Z)$.
Apply the triangle inequality, then let $\eta_2$ and
$\delta_1$ tend to zero in the error of \eqref{eq:remove}.
We have proved
\[
              \sum_{1\le |j|\le Z/(\log Z)^{1/200}}
                                     |S_j|^2=o(Z^2).
\]
For Parseval the normalised interval coefficients have
modulus at most $\min(1/Z,1/(h|j|))$. On dyadic ranges
above this cutoff use \eqref{eq:ls}, for a total of
$O((\log Z)^{1/100}/h^2)=o(1)$. This proves the lemma.
\end{proof}

\section{Many determinants with an opposite pair}\label{sec:pairs}

Fix a witness $w$ in the first case of Proposition~\ref{pr:places}.
From now on all lower bounds may depend on $P,w$, and
all constants in size conditions are fixed in terms of them.
We use a cutoff $R_0$ above the prime divisors of $q_*W$.
It is essential that the following lower bounds have constants
independent of $R_0$. Thresholds for $X$ may depend on $R_0$.

\begin{prop}\label{pr:pairs}
For every sufficiently large fixed $R_0$ and all sufficiently
large $X$, there are $\gg H$ integers $h\asymp H$ such that
\begin{equation}\label{eq:h}
                M^2\mid h,\qquad \sum_{p\mid h}1/p\le C_1
\end{equation}
with $C_1$ fixed, and each gives $\gg Y$ distinct incidences
\begin{equation}\label{eq:pairs}
 \begin{split}
   de&=G_{h}(n),\quad n,d,e\asymp Y,\quad e\ge100d,\quad f(de)=-1,\\
     &n\equiv d\equiv e\equiv1\bmod M,\quad (de,h)=1,\quad
                       p^2\nmid de\quad(p\le R_0).
 \end{split}
\end{equation}
\end{prop}
\begin{proof}
First work over the full angular period. Take two primitive
ideals of $\HH$ of norms in $[Y,2Y)$ and $[256Y,512Y)$,
both norms prime to $W$, with no prime square $p^2$
for $p\le R_0$ dividing their product. There are $\gg Y^2$
such pairs uniformly in the stated sense.
Indeed count generators in a period in the fixed congruence
class. The regions are dilates by $\sqrt Y$ of bounded
regions of positive area with piecewise smooth boundary.
Away from $q_*W$, excluding a nonprimitive vector or a prime
square in the product of the norms costs $O_P(1/p^2)$
in local density. For primitive vectors this follows from
the at most two isotropic lines at a good prime and simple
lifting on each line away from the origin. A unit residue
for each vector is always allowed. Thus the product of
local densities is bounded below. For primitivity beyond
a fixed cutoff, representatives have coordinates $O_P(\sqrt Y)$,
so there are $O_P(Y/p^2)$ possible nonzero vectors divisible
by $p$ for $p\ll_P\sqrt Y$, and none above. This justifies
passage from finitely many local tests.

If the two norm signs agree, multiply the second ideal by
$(w)$. Otherwise leave it unchanged. The two signs are now
opposite, the constraints on prime squares remain true and
both ideals are still primitive in the required ray class.
Indeed $W$ is squarefree and both initial norms were prime
to $W$. There are at most two preimages. Thus $\gg Y^2$
pairs of opposite signs obey the square conditions, with
second norm in one of $[256Y,512Y)$ and $[256WY,512WY)$.

To apply Lemma~\ref{lem:angular}, first exclude from the
individual ideal counts those with a square $p^2$ in their
norm for $p\le R_0$. These are fixed profile tests.
The remaining condition on the product is that
the two profiles have disjoint support up to $R_0$.

Work in a narrow cone near the positive real axis, in the
unnormalised $t$ coordinate. For $x$ in a small fixed interval
within this cone, use sectors
\[
           [x,x+H/Y),\qquad [x+2H/Y,x+3H/Y).
\]
For either sign and profile on each annulus of norms
$[Z,2Z)$ its count in the corresponding sector equals
$H/(YP_*)$ times the full count plus an error of $L^2$
norm $o(H)$ in $x$. This follows from
Lemma~\ref{lem:angular} with its interval parameter $h=ZH/(YP_*)$, by taking
$(1\pm f)/2$. The period may be chosen to contain the cone.
Multiply these estimates, integrate and sum over compatible
profiles and opposite signs. The error by Cauchy--Schwarz
is $o_{R_0}(H^2)$, whereas the main term is $\gg H^2$
with constant independent of $R_0$ by the full count.
Each pair contributes for a set of $x$ of measure at most
$H/Y$. This gives $\gg HY$ pairs of generators $z,z'$
in the two sectors. The earlier multiplication by $w$
was used only on the full count.

Let $b$ be their determinant in the integral basis $1,\xi$.
It is a positive multiple of $q_*$ of size $\asymp H$.
Indeed it is a fixed positive multiple of the geometric
mean of the norms times the sine or hyperbolic sine of the
angular difference. For $p\le R_0$ dividing $b$ the two
primitive columns are nonzero and proportional modulo $p$.
Thus neither norm can be divisible by $p$.
For larger primes $p\mid b$, the proportion of classes with
either norm divisible by $p$ is $O(1/p)$ among matrices of
determinant $b$ and primitive first column. The first column
must be on an isotropic line, or the second column must be
zero. By Lemma~\ref{lem:box} at modulus $p$, for each such
$b$ this costs $O(Y/p+p^3 X^{4/5})$ pairs, covering the
coordinates in the cone by boundedly many boxes at scale $Y$.
There are $O(H/p)$ such determinants, so the total cost is
\[
           O\left(HY\sum_{p>R_0}p^{-2}\right)+o(HY).
\]
Also the sum of $\sum_{p\mid b}1/p$ over all pairs is
$O(HY)$ by the bound $O(Y)$ per determinant.
Take $R_0$ sufficiently large and discard the pairs with
that sum larger than a sufficiently large fixed $C_1$.

Finally write $z=x_1+y_1\alpha$, $z'=x_2+y_2\alpha$.
Since $m_0\OO\subseteq\Z[\alpha]$, both pairs of coordinates
are congruent to $(1,0)$ modulo $M^2$. We have
\[
    \overline z z'=n+h\alpha,\qquad
    h=x_1y_2-y_1x_2=b/m_0,\qquad d=\NN z,\quad e=\NN z'.
\]
The ranges, congruences and signs give \eqref{eq:pairs}.
The content of $n+h\alpha$ divides $b$, which is prime
to $de$. At each split prime dividing $d$ the ideal of this
element therefore uses only one of the two prime ideals.
At the other primes there is no ambiguity. Thus $b,n,d$
specify the ideal of $\overline z$ uniquely. In the small
cone there is at most one generator for this choice and
$z'$ follows by division. This gives $\gg HY$ distinct
incidences over $O(H)$ indices, with $O(Y)$ per index by Lemma~\ref{lem:box}.
We can also demand
\begin{equation}\label{eq:tailh}
             \sum_{\substack{p\mid h\\p>R_0}}1/p\le R_0^{-1/2},
\end{equation}
since only $O(H/\sqrt{R_0})$ integers $h$ fail this
by summing over multiples. This proves the claim.
\end{proof}

\section{Exchanging large and small primes}\label{sec:choices}

For each of the $\gg H$ integers $h$ in
Proposition~\ref{pr:pairs} we have $\gg Y$ choices of
$n,d,e$. We use \eqref{eq:tailh} throughout.
The two primes exchanged in the example of
Section~\ref{sec:values} on each side played different
roles. We will have a prime $q_i$ to remove from $d_i$ and a
prime $p_i$ of $F$ to insert in its place. The pair will
give us the required size and residue. We will also
redistribute smaller primes. They will be needed to bound
the contribution of a single argument.

\subsect{The primes to be removed}
Fix disjoint intervals of split rational primes
\begin{equation}\label{eq:qisize}
   X^{a_i}\le q_i\le X^{b_i},\quad q_i\mid d_i\quad(i=1,2),
         \qquad 0<a_1<b_1<a_2<b_2<10^{-5} .
\end{equation}
We can choose the exponents so that these two primes exist
on all but an arbitrarily small proportion of the lower
bound in \eqref{eq:pairs}. Indeed, by
Lemma~\ref{lem:box} in the covering boxes, the number
of primes of one interval dividing the corresponding
factor has model mean $\log(b_i/a_i)+o(1)$ and variance
bounded by the mean. This follows by \eqref{eq:local},
Mertens' theorem in fixed progressions and independence
at different primes in the main term. For the second
moment even the products of two moduli are at most
$X^{2b_2}$ and there are at most $q^3$ classes at
modulus $q$. The total error is $o(Y)$. Apply the
box upper bound to the squared deviation and take
$b_i/a_i$ sufficiently large. Each incidence has $O(1)$
choices of the two primes. Fix the exponents from now on.

Choose
\[
  0<\theta_0<\min(a_1/1000,(a_2-b_1)/10)
\]
and take all dyadic intervals $[K,2K)$ contained in
$[X^{\theta_0},X^{2\theta_0}]$. We may take $c/K,t/K$
in any fixed subintervals of $[1,2)$ of positive length.
Initially take all of $[1,2)$.

\subsect{The small primes and their assignments}
Use the set and sum
\begin{equation}\label{eq:sieve}
 \begin{split}
 \cS&=\{p\text{ split}:\ell^4<\log p\le L/\ell^4\},\\
 \LL&=\sum_{p\in\cS}2/p=\ell-8\log\ell+O_P(1).
 \end{split}
\end{equation}
Write $S(g)=\{p\in\cS:p\mid g\}$ for a nonzero integer $g$,
and $U(J)=\prod_{p\in J}p$ for a subset of $\cS$.
The sum in \eqref{eq:sieve} follows again by Mertens'
theorem. The lower cutoff makes errors of order $1/p^2$
summable with an error smaller than any power of $1/L$.
The upper one ensures that even a list of $\ell^2$
of these primes has product $X^{o(1)}$.

Choose $J_i\subset S(d_i F)$ and set
\begin{equation}\label{eq:si}
    s_i=\frac{p_i}{q_i}\frac{U(J_i)}{U(S(d_i))},
       \quad p_i\mid F,\quad p_i\text{ a split prime},\qquad
                   s_iH/c_i\in\cI_i .
\end{equation}
Here $\cI_i$ is a fixed interval of positive length in
a compact subset of $(0,\infty)$. We choose these intervals
as in Section~\ref{sec:plan}, or as in Section~\ref{sec:last}
for the final localisation. The primes $p_i$ will be of
size $q_i K X^{o(1)}$, so all four primes are distinct
and exceed $X^{a_1}$, apart from possible equality at an
endpoint for $q_1$. Each $p_i$ has a bounded number
of choices once $F$ is given. Conversely, when we count
over the matrices we will be able to sum over $p_i$
before imposing $p_i\mid F$.

Put
\begin{equation}\label{eq:parameters}
                   z=4/5,\qquad u=9/10,\qquad v=1/10 .
\end{equation}
A \emph{path} consists of the starting incidence, the two
indices, the four primes and the two assignments above,
subject to the conditions in this section and the next.
Require the five lists
\begin{equation}\label{eq:lists}
                  S(d),\ S(e),\ S(F),\ S(r_1),\ S(r_2)
\end{equation}
to be disjoint, to avoid the primes of $hct$, and to have
no prime occurring to exponent two or more in the respective
integer. Require their sizes to be within $\ell^{2/3}$ of
\[
                      \LL,\quad\LL,\quad z\LL,\quad v\LL,\quad v\LL
\]
respectively. Require also
\begin{equation}\label{eq:fairsize}
     \big||S(D_i)|-u\LL\big|,\ \big||S(E_i)|-u\LL\big|
                                                  \le 10\ell^{2/3}.
\end{equation}
With these conditions $D_i,E_i$ in \eqref{eq:redistribute}
are integers and $S(D_i)=J_i$. Given the first three lists
in \eqref{eq:lists}, independent fair choices of the two
subsets meet \eqref{eq:fairsize} with probability $1-o(1)$,
by the variance of a binomial variable and $2u=1+z$.
We explain the role of $u+v=1$ in Section~\ref{sec:count}.

There is at most one assignment $J_i$ for given
$d_i,F,h,c,t,p_i,q_i$ satisfying \eqref{eq:lift}.
Two choices would give congruent products $U(J_i)$
modulo $c_{i0}$, since all the other factors are units
there. The products are $X^{o(1)}$ and $c_{i0}\gg X^{\theta_0}$,
so they must agree. This observation will control repetitions
of the same indices and starting factors.

\subsect{Restrictions on the complementary factors}
For the finitely many $p\mid M$ fix $n_0$ with
$P(n_0)\ne0$, imposing $p^2\nmid P(n_0)$ there in the
squarefree case by \eqref{eq:sf} and the Chinese remainder
theorem. We require
\begin{equation}\label{eq:rsmall}
   v_p(r_i)=v_p(P(n_0))\quad(p\mid M),\qquad
            p\nmid r_i\quad(p\le R_0,\ p\nmid M).
\end{equation}
To control the choices of the complementary factor $r_i$
we also exclude all primes outside $\cS$ between $R_0$ and
$X^\sigma$ from $r_i$, for a sufficiently small fixed
$\sigma>0$. We will take $\sigma<a_1/1000$ in
Section~\ref{sec:local}. Only split primes have to be
sieved in this range by \eqref{eq:common}.
Write
\begin{equation}\label{eq:outside}
 \cB=\{R_0<p\le X^\sigma:p\text{ split},\ p\notin\cS\},
           \qquad J_{\cB}=\prod_{p\in\cB}(1-2/(p+1))^{-1}.
\end{equation}
For $R_0$ fixed and $X$ sufficiently large, by Mertens'
theorem,
\begin{equation}\label{eq:compensate}
       J_{\cB}\log R_0\asymp_{P,\sigma}\ell^8,\qquad
          \exp(\LL) J_{\cB}\log R_0\asymp_{P,\sigma} L.
\end{equation}
In particular the implicit constants are independent
of $R_0$.

\section{Counting the indices and the large primes}\label{sec:tags}

We give the local conditions on $c,t,p_1,p_2$ and count
the choices up to the point where $p_i\mid F$ is tested.
The lower bounds are uniform as $R_0$ increases, with the
threshold for $X$ allowed to depend on $R_0$.

\subsect{Two indices}
For $h,n,d,e$ in \eqref{eq:h}, \eqref{eq:pairs}
and \eqref{eq:tailh} take
\begin{equation}\label{eq:indices}
 \begin{split}
   &(c_0,t_0)=(c_0 t_0,h)=1,\qquad
                   t_0d+c_0n\equiv h/M\bmod h,\\
   &\sum_{p\mid ct}1/p\le C_2,\qquad
              \sum_{\substack{p>R_0\\p\mid ct}}1/p\le R_0^{-1/2},
                       \qquad p^2\nmid F\quad(p\le R_0).
 \end{split}
\end{equation}
We also avoid all primes of $S(de)$ in $ct$.
For each $K$ these conditions give $\asymp K^2/H$
pairs when $C_2$ is sufficiently large, $|S(de)|\le\ell^2$
and $R_0$ is sufficiently large. We may discard
$O_{R_0}(KL^{-10})$ exceptional integers from either index.

Indeed, $c_0$ runs over units modulo $h$, and for each
one the congruence fixes $t_0$ in a unit class modulo $h$.
The ratio $\varphi(h)/h$ is bounded below by \eqref{eq:h}.
At a prime of $M$ we have $F\equiv1\bmod p$. At a prime
$p\mid h$ outside $M$, $m_1$ runs uniformly modulo $p^2$
as $t_0$ is lifted in its progression with $c_0$ fixed.
Since $p\nmid cd$, at most two of these classes out of
$p^2$ give $p^2\mid F$ by $dF=G_c(m_1)$.
At $p\nmid h$ the pair is locally unrestricted.
Discard $p\mid(c_0,t_0)$ and $p^2\mid F$. The proportion
lost is $O(1/p^2)$ and some choices remain. Indeed the
form giving $h^2F$ has discriminant $h^2\Delta$ and
at most two isotropic lines modulo $p$ with simple
lifting away from the origin.

These proportions multiply at primes up to $R_0$ by
the Chinese remainder theorem. The modulus $h$ times
a fixed multiple depending on $R_0$ is much smaller
than either index interval. Thus the number of choices
after these tests is $\gg K^2/H$ with constant independent
of $R_0$. For common primes $p>R_0$ outside $h$ the
additional loss is at most
\[
  \ll\sum_{R_0<p\ll K}\left(\frac{K^2}{hp^2}+\frac Kp\right)
                    \ll K^2/(hR_0)+K\log K.
\]
Among the original pairs the proportion with $p\mid c_0t_0$
is $O(1/p+h/K)$ if $p\nmid h$. Summing this with weights
$1/p$ and applying Markov's inequality proves the claims
on the reciprocal sums. Summation over $S(de)$ gives a
negligible cost. Each exceptional integer in either variable
removes $O(K/h)$ choices by \eqref{eq:initialclass}.

\subsect{Classes for the primes to be inserted}
At primes of $M$ impose $y_i\equiv n_0$ modulo a fixed
number supported there, with valuations larger than those
of $P(n_0)$. This just lifts the first congruence
in \eqref{eq:lift}, since $d_i$ and $c_i/M$ are units
at these primes. It gives the first condition of
\eqref{eq:rsmall} and both $D_i,E_i$ are units there.
At $p\le R_0$ outside $M$ require $p\nmid r_i$ as follows.
If $p\nmid c_i$ use
\begin{equation}\label{eq:quad}
       s_i A c_i^2 r_i=d_i s_i^2-(2m_i+c_i B)s_i+F .
\end{equation}
The discriminant is $c_i^2\Delta$, nonzero modulo $p$.
At most two of $p-1$ unit classes are excluded and
none are excluded for inert $p$. If $p\mid c_i$, lift the
second congruence of \eqref{eq:lift} once. The $p$ lifts
give all values of $w_i\bmod p$ in \eqref{eq:rational},
with discriminant $h^2\Delta$. At most two lifts are
lost at a split prime and none at an inert prime.
At split primes keep exactly $p-3$ of the $p-1$ or
$p-2$ of the $p$ choices, respectively, taking the first
permissible ones in the usual residue order.

In \eqref{eq:si} all the factors other than $p_i$ are
units at the primes of these conditions. Thus for given
small assignments and removed primes, \eqref{eq:lift}
and the lifts above specify classes of $p_i$ modulo
$c_i$ times a fixed integer depending on $P,R_0$.
We impose them among the units. We have $s_i\equiv1\bmod M$,
and all primes involved in the quotient other than $p_i$
are split. As the conductor of the quadratic character
divides $M$, the prescribed classes force $p_i$ to split.
The proportion of admissible classes among the units
is comparable to
\begin{equation}\label{eq:propclass}
            \frac{1}{\varphi(c_{i0})\log R_0}
                          \asymp \frac1{K\log R_0}
\end{equation}
by the Chinese remainder theorem, Mertens' theorem at
split primes and \eqref{eq:indices}.

For later use the decisions up to this point, apart from
divisibility by primes of $\cS$ and the four large primes,
can be made from $n,d,e$ modulo $h^3$ times an integer
fixed in terms of $P,R_0$, the indices, lists and choices
of primes. In particular at the varying part $c_{i0}$ of
the modulus, the congruence $h s_i\equiv c_{3-i}$ does not
read $m_i$. This will let us work with many choices in
the same box.

\subsect{The price of a prime in its classes}
For the $p_i$ in the interval prescribed by \eqref{eq:si}
and in the preceding classes, before testing $p_i\mid F$,
we have
\begin{equation}\label{eq:price}
                 \sum_{p_i}\frac{2}{p_i+1}
                              \asymp\frac{1}{KL\log R_0}
\end{equation}
outside an exceptional set of $O_{R_0}(K L^{-10})$ values
of $c_i$ for each $K$. Exclude these indices from now on.
This estimate is uniform over the allowed choices of the
other data.

To verify it, all relevant intervals have fixed ratios
greater than one and endpoints between $X^{a_1}$ and
$X^{2b_2}$ for large $X$. Cover this range by $O(L)$
intervals of a fixed smaller ratio, so that each interval
we need contains one and meets boundedly many. Apply
Bombieri--Vinogradov in the form \cite[(1.1)]{Maynard}
to the endpoints. All moduli are at most a fixed multiple
of $X^{2\theta_0}$, well below the square root of the
smallest endpoint. For an endpoint $Z$, the sum over
moduli of the maximum error over reduced classes is
$O_N(Z L^{-N})$ for any $N$. Discard the moduli with
error larger than $Z/(mL^2)$ for modulus $m$. Markov's
inequality, $m\ll_{R_0}K$ and the number of endpoints
give the claimed exceptional set. On the remaining moduli
the prime number theorem gives the required bounds in
each class of the smaller intervals. Use \eqref{eq:propclass}
and sum over the classes. The constants after this
exclusion are independent of $R_0$.

For upper bounds, if $Z\gg X^{a_1}$ and $m\le X^{a_1/2}$,
we will repeatedly use
\begin{equation}\label{eq:BT}
     \sum_{\substack{Z\le p\le C_3 Z\\ p\equiv b\bmod m}}\frac{2}{p}
                      \ll_{C_3,a_1}\frac{1}{\varphi(m)L}
                 \qquad ((b,m)=1,\ C_3>1)
\end{equation}
by Brun--Titchmarsh \cite{MV}. Here is also a direct proof
of the order needed. Sieve the progression in $[Z,C_3Z]$
by primes $l\le X^\rho$ outside $m$. For a squarefree
product $b_1$ of those primes, the count of multiples is
$(C_3-1)Z/(m b_1)+O(1)$. Use the upper polynomials of
Section~\ref{sec:length}, with the prime two in its own
block if present. For fixed truncation parameter $s$ and
$C_s\rho<a_1/4$ the total remainder is $O(X^{a_1/4})$.
The product of absence probabilities is
$\ll_\rho m/(\varphi(m)L)$ by Mertens' theorem. This gives
\eqref{eq:BT} since all the primes being counted survive
the sieve. Thus we can impose additional congruences with
no further exceptional set.

\section{How much weight can a single argument carry?}\label{sec:count}

For $0<a\le1$ let
\[
             W_a(g)=\exp((1-a)\LL)a^{|S(g)|}.
\]
For $g=r_i$ put
\[
    V(g)=W_v(g)J_{\cB}\log R_0
\]
on the required size window for $S(g)$, with the valuations
and exclusions in \eqref{eq:rsmall} and \eqref{eq:outside},
and zero otherwise. For $J\subset S$ and $0<b<1$ put
$\pi_b(J;S)=b^{|J|}(1-b)^{|S|-|J|}$.
This is the probability of choosing $J$ when each
element of $S$ is retained independently with probability $b$.

Give each path the weight
\begin{equation}\label{eq:pathweight}
         W_z(F)V(r_1)V(r_2)
                 2^{-|S(dF)|-|S(eF)|}.
\end{equation}
The last factor makes the two assignments in \eqref{eq:si}
fair. In the reverse direction, one uses the identity
\begin{equation}\label{eq:change}
     W_z(F)2^{-|S(d_i F)|}
     =W_u(D_i)W_u(E_i)\,\pi_{1/(1+z)}(S(d_i);S(d_i F)).
\end{equation}
Indeed, by disjointness the full list of primes in the
two factors does not change. The two exponentials agree
by $2u=1+z$, and the equality for the powers follows
prime by prime.

Here are the two estimates we need.
\begin{prop}\label{pr:forward}
For suitable fixed $\sigma>0$ and all sufficiently large
fixed $R_0$, the total weight \eqref{eq:pathweight} of the
paths starting at incidences with $f(de)=-1$ is
$\gg HX/L$ for all sufficiently large $X$.
\end{prop}

Fix one of the four positions in \eqref{eq:common}.
Write $P(y)=d_* r$ for this output, so $d_*$ is $D_i$
or $E_i$ according to position and $r=r_i$.
Let $B_K(y,d_*,r)$ be the sum over paths with this
output and scale $K$ of \eqref{eq:pathweight} divided
by $W_u(d_*)V(r)$, dropping the sign condition on $de$.
It is zero if there is no such path. Conditions on the
other data and the ranges in this definition are the
same as in the forward count.

\begin{prop}\label{pr:reverse}
With the same choices, for each fixed position and $K$,
\begin{equation}\label{eq:reverse}
     \sum_{\substack{y\asymp X,\ P(y)=d_*r\\d_*\asymp KX}}
          W_u(d_*)V(r)\,B_K(y,d_*,r)^2
                  \ll(\log R_0)^3 X(H/L^2)^2 .
\end{equation}
\end{prop}

In both estimates the constants are independent of $R_0$,
and the estimates hold with fixed intervals in the size
conditions as described above, provided the initial count
has the stated lower bound. Before proving the propositions
we show why these normalisations suffice.

\subsect{From the two estimates to a density}
For each $s=\pm1$ at least one of the four positions carries
weight $\gg HX/L$ on outputs with sign $s$, by
\eqref{eq:four} and Proposition~\ref{pr:forward}.
Take that position and let $\Sigma_s$ be the sum of
$W_u(d_*)V(r)$ over the resulting \emph{distinct triples}
$(y,d_*,r)$. Given such a triple only boundedly many
dyadic $K$ can occur because $d_*\asymp KX$.
Cauchy--Schwarz and Proposition~\ref{pr:reverse}, summed
over $O(L)$ scales, give
\[
        HX/L\ll \Sigma_s^{1/2}
                \big((\log R_0)^3 XL(H/L^2)^2\big)^{1/2},
           \qquad
                   \Sigma_s\gg XL/(\log R_0)^3 .
\]
For one $y$, all primes of $\cS$ dividing $P(y)$ occur
exactly once in the product $d_*r$. The sum of
$u^{|S(d_*)|}v^{|S(r)|}$ over their allocations is
$(u+v)^{|S(P(y))|}=1$. Outside this list, up to $X^\sigma$
every exponent in $r$ is fixed, since inert primes in that
range outside $M$ cannot divide $P(y)$. Larger primes
have bounded total multiplicity. Hence the weight per
argument is at most
\[
                 \ll_{P,\sigma}\exp(\LL)J_{\cB}\log R_0
                     \ll_{P,\sigma} L
\]
by \eqref{eq:compensate}. This proves the claimed lower
bound on $\gg X/(\log R_0)^3$ distinct arguments $y\asymp X$.

In the squarefree case all these outputs avoid prime
squares up to $R_0$ in prime base. Indeed the factors
$d,e,F$ each do by \eqref{eq:pairs} and \eqref{eq:indices},
the redistributions preserve their valuations there, and
\eqref{eq:rsmall} gives the required conditions on $r$.
For primes above the cutoff we lose $O(X/R_0)+o(X)$
arguments by summing $O(X/p^2+1)$ up to $X^{2/3}$ and
using Lemma~\ref{lem:squaretail} above that point.
Take $R_0$ sufficiently large and then fixed. This leaves
$\gg X$ arguments in either case.

\subsect{The parameters in the two moments}
For the choice of exponents it is useful to record
\[
    I(a)=1-a+a\log a,\qquad
    \mathcal H(a,b)=(a+b)\log(a+b)-a\log a-b\log b.
\]
If $|S(g)|=a\LL+O(\ell^{2/3})$ then
$W_a(g)=L^{I(a)+o(1)}$. If the two lists of a partition
have the corresponding sizes with parameters $a,b$,
the probability of that assignment under independent choices
of bias $a/(a+b)$ is $L^{-\mathcal H(a,b)+o(1)}$.
Both statements follow on taking logarithms.
The exponents in \eqref{eq:parameters} allow us to choose
$\beta=3/10$ with
\begin{align}
     I(u)+I(v)+2-\mathcal H(1,z)-\mathcal H(u,u)
                         &<\beta,                 \label{eq:budgetback}\\
     \beta&<\mathcal H(1,1)-2-I(z)-2I(v)+4u\log 2 .
                                                     \label{eq:budgetforth}
\end{align}
The bounds on $\beta$ are $0.19072\ldots$ and
$0.52065\ldots$. The lower one controls a repeated return
to the same factors, the upper one a repeated choice
of the initial factors and the two indices.
No optimisation of these constants is needed.

\section{Estimating moments by local probabilities}\label{sec:local}

The assessments of the two moments will be made on the
boxes of Lemma~\ref{lem:box}. We give the comparison in
some detail. A small absolute error for a probability on
the scale of $1/K$ would not suffice, as $K$ is a power
of $X$. We separate three kinds of observations.
The lists in $\cS$ can be read successively. Conditions
at the large primes of \eqref{eq:qisize} and \eqref{eq:si}
keep their full local probabilities. The exclusions on
$\cB$ use a sieve of fixed relative precision.

\subsect{Directions of the forms}
For the forward count take the matrices of determinant
$h$ in \eqref{eq:krange}, with first and second columns
$v_0,w_0$, norms $d,e$ and cross term $2n+hB$.
For the return count use determinant one and
$G_1(Ay)=d_*(Ar)$ as in \eqref{eq:onerange}.
In the latter case exchange columns and reflect a row for
the box count as necessary, then read the identities in
the original order. At a fixed $h$ or $K$ we have boundedly
many boxes with total main terms $O(Y)$ or $O(X)$
respectively and with error $O(X^{0.77})$ per class.
Indeed the parameter $R$ in Lemma~\ref{lem:box} is $Y$
or comparable to $X/K$.

A direction $(a,b)$ refers to the line of coefficients of
$a v_0+b w_0$. Multipliers of the form value will be
specified when necessary. In the local model use independent
uniform matrix classes at the different primes, with
the prescribed determinant and primitive first column.
These are the probabilities in the main term of
\eqref{eq:box}. At a split prime $p$ outside $2\Delta$
and the determinant, the probability of vanishing of the
form modulo $p$ on any nonzero direction modulo $p$ is
$2/(p+1)$. Two distinct directions modulo $p$ give a joint
probability of $2/(p(p+1))$. In fact the inverse images
of the two isotropic lines of $Q$ are a uniform ordered
pair of distinct points of the projective line. Given
their generators the first image has $p-1$ possibilities
and the determinant fixes the second image. Thus for $j$
distinct directions modulo $p$ the probability of avoiding
all of them is exactly
\begin{equation}\label{eq:javoid}
                  \frac{(p+1-j)(p-j)}{(p+1)p}.
\end{equation}
After $k<p$ distinct directions have been avoided, a
specified further direction, different from those $k$,
has probability $2/(p+1-k)$ of being a zero.
The additional probability of vanishing modulo $p^2$
given a zero modulo $p$ is $1/p$, by lifting the first
combination as a primitive column. At inert primes there
is no vanishing modulo $p$.

When redistributing $d,e$ as $a d,e/a$ we can use
$a v_0,w_0$ with the common multiplier $1/a$ on the form.
In these new columns the directions of $F,r_1,r_2$ are
\begin{equation}\label{eq:dirs}
             (t,c),\qquad (w_1,-1),\qquad (-1,w_2)
\end{equation}
by \eqref{eq:basic} and \eqref{eq:rational}. At a prime
outside $hct$ where the ratios are units, varying $p_i$
in \eqref{eq:si} moves the direction of $r_i$ by an
invertible fractional linear map. This will control the
primes at which two directions become equal. The return
directions will be calculated in Section~\ref{sec:first}.

\subsect{The box comparison}
We state the bounds for the observations used below.
They apply after expanding moments of degree at most two,
one nonnegative sum at a time. In a box of main term $Z_0$
compare such a sum with $Z_0$ times its expectation under
the local model. For any fixed $\epsilon_1>0$, with
$\sigma$ sufficiently small in terms of $\epsilon_1$ and
the exponents for the large primes, the comparison has
relative error $\le\epsilon_1$ and additional absolute error
$O_{R_0}(X^{4/5})$. Without the sieve on $\cB$ the
relative error can be taken $O_N(L^{-N})$ for each fixed $N$.
Here are the scope and proof of this assertion.

\begin{enumerate}
\item We may use the classes modulo $h^3$ times an integer
fixed in terms of $P,R_0$ in the forward boxes. This
includes enough powers of two to read $n$ and the
congruences of Section~\ref{sec:tags}. The indices and up
to eight large primes are summed with the divisibilities
at these primes. In the return boxes, $h$ is an index of
a possible preimage. Its primes are treated separately
from $\cS$, just as in the forward count.
\item In $\cS$ we may read the lists of prime divisors of
the norms, including square tests, and choose subsequent
directions from previously read lists and assignments.
We restrict lists in the expansions to size at most
$10\ell^2$. The moments use only a bounded number of
lists starting from the two columns, and weights of
modulus at most a fixed power of $L$. Choices of
subsets of the lists and their probabilities are allowed.
\item On $\cB$ the sieve below will impose absence of
divisibility of up to four form values at primes outside
the indices in a term. At primes of indices we may omit
some or all of these conditions for upper bounds. For
the forward lower bound we will also estimate the loss
from a single additional divisibility at a prime of an
index.
\end{enumerate}

To prove the comparison, enumerate the indices, large
primes and all the indicated lists and assignments.
This enumeration is a partition for each observation
and a sum for each choice. For example, to test $p_i\mid F$
with $p_i$ in an interval and a class depending on the
list of $F$, first fix a possible list. The interval
and classes are now specified independently of the as
yet untested matrix entries at $p_i$. We sum over the
candidate primes with the divisibility test left in
each term. The choices in two copies of a moment may
differ, but both sets of lists must hold on the same
matrix. We impose their joint restrictions. At
each prime appearing in a list record the matrix class
to sufficient precision to evaluate all active tests.
Small prime factors moved by an assignment have valuation
of absolute value at most one in the ratio. At primes
of $\cS$ dividing an index use \eqref{eq:rational} with
the rational $w_i$ already fixed and integral at those
primes, instead of dividing a matrix entry by the index.
For the return calculation the same $w_i$ occur in
\eqref{eq:revdir} below. Thus a bounded power of the
prime suffices even for tests after division. For example
$p^{30}$ suffices, as \eqref{eq:dirs} and \eqref{eq:revdir}
involve at most three changes by small prime ratios and
the form is quadratic. In upper bounds we can also stop
testing a weight at a prime already exposed, as specified
below.

Once all these choices are fixed, absence on the remaining
primes of $\cS$ is a fixed local condition. At each such
prime it excludes a union of events of total probability
$O(1/p)$, since the ratios are units there. In particular
if $p\mid ct$, the first direction in \eqref{eq:dirs}
is primitive modulo $p$ and each of the other directions
has a unit coordinate. For the return count we need not
read new prime lists at primes of the indices if they
are excluded from the lists in the path being counted.
The lists needed before an index has been chosen are
read without this omission. In fact we may test
avoidance of the primes of $\cS$ dividing the indices
in all the lists of a return. Away from earlier lists
the basis $V_0,Z$ in \eqref{eq:revdir} has determinant
$h s_1$. This is a unit at small
primes under consideration and $w_1,w_2$ are integral.
The direction of the missing factor has a unit first
coordinate.

Expand the absence condition on $\cS$ by Bonferroni up
to the consecutive even and odd orders nearest to
$\ell^2$. Under independence the difference of the
expectations is bounded by
\[
                        (C\ell)^j/j!\ll_N L^{-N}
                                      \quad(j=\ell^2+O(1)).
\]
The absence probability itself is at least $L^{-C'}$.
Thus the error is relative even for fixed lists and
residues. In particular, the probabilities of the
prescribed divisibilities by large primes remain as
factors in these error estimates.

For $\cB$ use the same upper and lower polynomials as in
Section~\ref{sec:length}, on the blocks
$2^{-j-1}\sigma L<\log p\le2^{-j}\sigma L$. Here we use
the polynomials for absence of the union of the indicated
tests. The probability of that union is at most $8/(p+1)$.
The block sums are bounded absolutely and the block
absence probabilities bounded below by an absolute
constant for $R_0$ sufficiently large. Include $\cS$ as
one additional block with its own orders as above. The
product upper bound and the lower bound obtained by
subtracting one difference at a time therefore approximate
the joint absence probability to relative precision
$\epsilon_1$. For this, take the initial order $2s$ on
$\cB$ sufficiently large and then take
\[
      0<\sigma<a_1/1000,\qquad
           \sigma\sum_{j\ge0}(2(s+j)+1)2^{-j}<10^{-4}.
\]
The choice is independent of $R_0$.

At a prime of an index, a test of $r_i$ on $\cB$ is
kept out of these polynomials. If $p\mid h$ it can
be evaluated from the modulus containing $h^3$ by
\eqref{eq:terminal} and \eqref{eq:basic}. Otherwise
\eqref{eq:rational} with known $w_i$ suffices. No
uniform direction law is required at such a prime.

For a bound on the distribution error in these expansions,
the $\cS$ moduli are $X^{o(1)}$, even after taking the
indicated powers. There are $X^{o(1)}$ choices of lists
and subsets, by the upper endpoint of $\cS$ and the
length bounds. The product of up to eight large primes
is at most $X^{16b_2}$ and there are at most eight indices,
each at most $X^{2\theta_0}$ for large $X$.
Including the sieve, a possible additional prime in
$\cB$ and the fixed congruences, the modulus is at most
$X^{1/500}$. The number of choices of indices, large
primes and terms of the sieve taken together is
$\ll X^{1/500}$, with factors $X^{o(1)}$ allowed for
assignments and the choice of blocks. Even counting all
$q^4$ matrix classes for each modulus $q$ and including
powers of $L$, the total error is $O_{R_0}(X^{4/5})$
by the per-class bound above. This proves the comparison.

This argument only compares sums within boxes. For a
nonnegative quantity on a range of incidences we can
use a covering by boxes to get an upper bound. When
applying it to a square with both signs in its expansion,
we compare the separate nonnegative terms first and
use nonnegativity of the entire square for the covering
step. In particular we will not use the local model
to predict any signs of $f$.

\section{Successive lists and coincidences of directions}\label{sec:shift}

Two further estimates describe the expectation in the
box comparison. In the first we have already seen some
lists on $\cS$ and want to test new directions. In the
second we need a bound on the loss from intersections of
directions in the sieve on $\cB$.

\subsect{Fresh observations on the small primes}
In the local model condition on the lists already read
and on the residues at the primes in them. At untouched
primes, independent matrices remain with just the
previous absences imposed. The following statement
applies at such a stage. An omitted set of primes on
which some earlier absences were not imposed can be
handled by using only the actual absences at each prime.

\begin{lem}\label{lem:fresh}
Consider a bounded number of new rational directions of
height $X^{O(1)}$, distinct over the rationals from one
another and from the previous directions, whose heights
satisfy the same bound. At the untouched primes in $\cS$
outside the indices, suppose that each form value is
given by its primitive direction times a unit.
The resulting new lists there are within $O_N(L^{-N})$
in total variation of independent lists with probabilities
$2/p$ on $\cS$, for every $N>0$. This includes the cost
of adding the already observed positions and primes of
indices to the independent lists. We may exclude prime
squares at the new positions at the same cost.
\end{lem}
\begin{proof}
At a prime where all the new directions are distinct
modulo $p$ and distinct from the old ones, use
\eqref{eq:javoid}. With $k$ distinct old directions
avoided, each marginal is $2/(p+1-k)=2/p+O(1/p^2)$
and the probability of two specified successes is
$2/((p+1-k)(p-k))$. As the number of directions is
bounded, the total variation error at this prime
is $O(1/p^2)$. At primes of
coincidence the error is $O(1/p)$. Each coincidence
requires divisibility of a nonzero determinant of
size $X^{O(1)}$, and
\[
   \sum_{\substack{p\in\cS\\p\mid m}}\frac1p
        \ll L\exp(-\ell^4)\qquad(0<|m|\le X^{O(1)}).
\]
The same estimate applies to primes of indices, and
$O(\ell^2)$ previously seen positions have negligible
reciprocal sum. Sum the local errors, including the
square probability from lifting.
\end{proof}

All directions used below have the stated heights by
the size bounds and the fact that the products of small
primes moved are $X^{o(1)}$. In an independent list of
probabilities $2/p$ the expectation of $W_a$ is
$1+O_N(L^{-N})$, since the local factors before the
exponential are $1+2(a-1)/p$. In the normalised weighted
law the probabilities are $2a/p+O(1/p^2)$, so the mean
size is $a\LL+o(1)$ and the variance is $O(\ell)$.
In particular its window of radius $\ell^{2/3}$ has
probability $1-o(1)$. For the two original columns,
conditional on the union of their lists being regular
(no squares or intersections), the assignment is
exactly fair by \eqref{eq:local} and independence across
primes. Excessively long original lists cost
$O_N(L^{-N})$ in probability by the same intersection
bound as in Section~\ref{sec:local}.

Lemma~\ref{lem:fresh} concerns only new observations.
At primes already read, for upper bounds on $W_a$
with $a\le1$ we can omit their decreasing factors once
the count restriction is dropped. For lower bounds
we check the old positions separately. Also, the
lemma gives a small absolute error for a bounded test
of the lists. We will apply it with probabilities of
large prime conditions still present, or after summing
these conditions with uniform bounds.
In particular we do not multiply this absolute error
by the number of possible lists. Given the earlier
observations, an average over new lists with test
bounded by $L^C$ changes by $O_N(L^{C-N})$. This
applies also if a sum over subsets with probabilities
has already been taken inside the test. The larger
bound $X^{o(1)}$ for the number of lists in
Section~\ref{sec:local} is used with errors saving
a power of $X$.

\subsect{The exterior sieve}
At $p\in\cB$ outside all indices in a term, with $j\le4$
directions to avoid, the absence probability is at least
\[
              (1-2/(p+1))^j(1-O(1/p^2)).
\]
It is at most
\begin{equation}\label{eq:collision}
 (1-2/(p+1))^j
 \left(1+O(1/p^2)+\frac{C}{p}
           \sum_{a<b}\ind_{\ell_a=\ell_b\bmod p}\right),
\end{equation}
where $\ell_a$ are the directions. These bounds follow
from the union bound and the first pair correction.
Omitting the tests at primes of the indices for upper
bounds costs a factor $1+O(R_0^{-1/2})$ relative to
$J_{\cB}^{-j}$, by \eqref{eq:tailh} and \eqref{eq:indices}.
The same holds if two sets of indices occur.

Suppose two directions are being compared and, after
the other choices, a large prime $l$ moves just one
of them by a fractional linear map invertible at all
the primes considered. Suppose $l$ is in an interval
$[Z,C_3Z]$ with $Z\gg X^{a_1}$, and in a unit class
modulo $m\ll_{R_0}X^{2\theta_0}$ coprime to all these
primes. Let $D(l)$ be their determinant after clearing
denominators that are units at the primes considered.
For any fixed $C>0$, writing $\cB'$ for the primes under
consideration,
\begin{equation}\label{eq:excess}
 \sum_l\frac{2}{l}
  \left(\prod_{\substack{p\in\cB'\\p\mid D(l)}}(1+C/p)-1\right)
          \ll_C\frac{1}{\varphi(m)L}\big(R_0^{-1}+o_{R_0}(1)\big) .
\end{equation}
The implicit constants may depend on the fixed intervals
and exponents.

Indeed exact rational coincidence takes at most one $l$,
and the product is at most $L^{O_C(1)}$. For nonzero
$D(l)$ expand on squarefree divisors $b>1$. If $b\le X^\sigma$,
coincidence fixes at most one class modulo $b$.
Use \eqref{eq:BT} at $mb$ and sum
\[
           \sum_b \frac{C^{\omega(b)}}{b\varphi(b)}
                        \ll_C 1/R_0 ,
\]
where the prime factors exceed $R_0$. Larger divisors
cost $X^{-\sigma+o(1)}$ pointwise by the divisor bound
and the polynomial height. This proves \eqref{eq:excess},
also with a fixed power of the product on increasing $C$.

For several pairs in \eqref{eq:collision} bound the
product of the excess factors by the arithmetic mean
of their corresponding powers. Thus each pair can use
its own free prime for \eqref{eq:excess}. For a union
of available classes sum the bound over those classes.
In the forward count this retains the proportion in
\eqref{eq:propclass}. The error is then $O(1/R_0)+o_{R_0}(1)$
relative to the bound in \eqref{eq:price}. For the
reverse count the Brun--Titchmarsh upper bound alone
will suffice.

\section{Producing enough paths}\label{sec:cells}

\begin{proof}[Proof of Proposition~\ref{pr:forward}]
Fix $h$ from Proposition~\ref{pr:pairs} satisfying
\eqref{eq:tailh}. Our starting incidences have been
chosen for a sign at $G_h(n)$. To make the box estimates
useful we need a quantity that stays constant on many
factorisations with that same sign.

\subsect{Groups of initial assignments}
First fix $q_1,q_2$ in \eqref{eq:qisize}. We sum over
such choices, always keeping their divisibilities.
Discard incidences irregular on $\cS$ or with
$S=S(de)$ of size outside
$2\LL\pm \ell^{2/3}/4$. The loss is $o(Y)$ by the
box comparison, \eqref{eq:local} and the variance
of the union size. The observed subset $J_*=S(d)$
is fair given the regular union. At fixed $n$ and
fixed parts of $d,e$ outside $\cS$ every subset $J\subset S$
gives a factorisation by replacing $d,e$ with
\[
           a_J d,\ e/a_J,\qquad a_J=U(J)/U(J_*) .
\]
Group these choices by
\begin{equation}\label{eq:group}
             \left\lfloor \delta_1^{-1}\log U(J)\right\rfloor,
                        \qquad U(J)\bmod M ,
\end{equation}
where $\delta_1>0$ is fixed and sufficiently small.
There are $O_{M,\delta_1}(L)$ groups, since
$|S|\le\ell^2$. Within each group the factors change
by ratios in $[\exp(-\delta_1),\exp(\delta_1)]$.
We allow for this enlargement in the size ranges.

Write $N$ for the number of assignments in the observed
group. We may suppose
\begin{equation}\label{eq:many}
          N\ge 2^{|S|}/(L\ell)
                   \ge L^{2\log 2-1-o(1)}
\end{equation}
and that at least half the assignments give the required
first two counts in \eqref{eq:lists}. Indeed, in the
model the total probability of the groups failing the
first condition is $O_{M,\delta_1}(1/\ell)$ by their
number. For the second, charge each failing group to
twice the fair mass of the excluded assignments in it
and use the binomial variance. These properties use
only the first lists and assignment. By the box
comparison the cost is $o(Y)$.

Take whole groups meeting the remaining family in
\eqref{eq:pairs}. All members have the same negative
sign at $de$ and the same primes $q_1,q_2$ removed from
the two sides. The conditions on $de$ at small primes
and primes of $h$ persist. The congruences modulo $M$
are unchanged since the ratio of the two assigned
products is one modulo $M$. The total size of these
groups, summed over $q_1,q_2$, is $\gg Y$ and $O(Y)$.

\subsect{Two averages on a group}
In a group sum over triples $(J,c,t)$, using all allowed
indices for the assignment $J$ as in
Section~\ref{sec:tags}, and only $J$ meeting the first
two count conditions. From here on $d,e$ in the rules
of a triple refer to the reassigned factors. The
congruences and square tests for the indices are
evaluated for those factors. The conditions so far use
the first small lists and residues modulo $h^3$ times
a fixed integer, as explained in Section~\ref{sec:tags}.

Let $\mathcal A$ be $HL/N$ times the sum over the
triples and all their continuations of the weights
\eqref{eq:pathweight}. Define $\mathcal A_0$ with the
same triples and normalisation by the following rule.
\begin{enumerate}
\item Draw a list for $F$ with independent probabilities
$2/p$ on $\cS$, requiring the size window of $F$ and
avoidance of $S$ and primes of the indices. Use the
weight $W_z(F)$ on this list.
\item Draw the two fair assignments in \eqref{eq:si},
retaining \eqref{eq:fairsize}. Sum over $p_i$ in the
prescribed intervals and classes with weight $2/(p_i+1)$
in place of $p_i\mid F$.
\item Replace each $V(r_i)$ by $\log R_0$.
\end{enumerate}
Take expectations over the draws, with weight zero for
discarded choices. Both averages are constant on the
group, since all assignments in it are available from
any member. For the box estimates extend the definitions
by zero on failure of the initial modular and list
conditions, \eqref{eq:many} or the condition on the
fraction of allowed assignments. These extensions do
not impose any sign or real size conditions on $n,d,e$.
In particular, on a matrix in a covering box evaluate
the modular and list tests also when a norm is negative,
using divisibility of its absolute value. The norms
are nonzero by anisotropy, including those on the new
rational directions. In this extension the ratio tests
are just the intervals in \eqref{eq:si}. The real
bounds for the outputs will follow on the selected
groups only.

On the groups under consideration
\begin{equation}\label{eq:mean}
                        \mathcal A_0\asymp 1 .
\end{equation}
Indeed, for each allowed $J$ the number of index pairs
per scale is $\asymp K^2/H$. The mass of the $F$ list
and fair assignments retained is $1-o(1)$ by the
weighted variance bound and the negligible reciprocal
sums on $S$ and the primes of the indices within $\cS$.
Each sum on the large primes has size
$\asymp1/(K L\log R_0)$ by \eqref{eq:price}. Thus the
mass before multiplication by $HL$, per allowed assignment,
is of order
\[
           \sum_K\frac{K^2}{H}\frac{(\log R_0)^2}
                         {(K L\log R_0)^2}\asymp\frac1{HL}.
\]
The same upper bound for $\mathcal A_0$ holds throughout
the comparison. The constants are independent of $R_0$
and $\epsilon_1$.

\subsect{The first moment}
We prove
\begin{equation}\label{eq:var}
 \sum_{\text{incidences and }q_1,q_2}
            |\mathcal A-\mathcal A_0|^2
       \ll (\epsilon_1+R_0^{-1/4})Y+o_{R_0}(Y)
\end{equation}
over the enlarged size ranges, with the divisibilities
in \eqref{eq:qisize}. We work first in the local model
of a box. Condition on the first observations, including
the residues at active small primes and modulo $h^3$
times the fixed modulus. The primes $q_i$ impose the
additional probability $\prod_i 2/(q_i+1)$ since those
primes are outside all these lists and moduli. These
probabilities have bounded sum over $q_1,q_2$.

For a fixed triple the direction of $F$ in the original
columns is $(ta_J,c)$. At the primes $p_i$ the two
divisibilities therefore have exactly the probabilities
in the rule for $\mathcal A_0$. These primes are distinct
from $q_1,q_2$ and the small primes. We can retain the
factors $2/(p_i+1)$ in all errors below, at fixed choices
of the preceding data.

The direction of $F$ is distinct from the axes.
At small primes outside $S$ use Lemma~\ref{lem:fresh}.
If $p\in\cS$ divides $ct$ then $p\notin S$ and $F$ is
already a unit there by \eqref{eq:basic}. At primes
of $S$ we check the old positions by integrating the
active residues, keeping the lists and their observed
assignment fixed. At a fixed root of $G_h$ modulo $p$,
and for fixed allocation, the nonzero norm is uniform
on the units modulo $p$, by \eqref{eq:fibre} and lifting.
If the allocation changes, the new unit is a fixed
multiple of the old vanishing norm divided by $p$.
This quotient too is uniform on the units after exclusion
of squares, by the lifting argument in
Section~\ref{sec:incidence}. Thus $p\mid F$ has probability
$O(1/p)$ at these positions by \eqref{eq:basic}, since
$ct$ is prime to $S$. The selection of the triple does
not use these active residues. To bound this loss, sum
the majorants \eqref{eq:price} for the large primes
and allow the remaining weights to cost powers of $L$.
The sum of $1/p$ over $S$ still makes the loss negligible.

Next use \eqref{eq:dirs} for the two complementary
factors. Except for negligible weight, their directions
are distinct over the rationals from each other, from
the axes and from the direction of $F$. For any such
equality, fixing all choices except one $p_i$ leaves
at most one value of that prime by \eqref{eq:wi}.
Compared with \eqref{eq:price} the cost is
$O_{R_0}(X^{-a_1+2\theta_0} L)$, which remains negligible
after multiplication by powers of $L$. At the previously
untouched small primes Lemma~\ref{lem:fresh} now gives
the two independent lists up to negligible error, so the
truncated $W_v$ have joint expectation $1+o(1)$ there.

At $p\in S(deF)$ vary the inserted $p_i$. After the
small primes have been moved, write $D_i=p_i D_i^0$
and $E_i=E_i^0/p_i$, with $D_i^0,E_i^0$ integral at $p$
and independent of the value of $p_i$ at that prime.
These local data can be read even if a factor $p$ has
been removed, by the precision of the active observations.
The discriminant in the resulting quadratic test for
$p\mid r_i$ is $c_i^2\Delta$, since $D_i^0 E_i^0=d_iF$.
It is nonzero modulo $p$. At primes of $\cS$ dividing
$ct$ use the same test, or \eqref{eq:rational} with a
lift when $p\mid c_i$. Each loss is $O(1/p)$ of the
scale of \eqref{eq:price}, by \eqref{eq:BT} in the
modulus multiplied by $p$. These losses are negligible
even with polynomial weights in $L$.

The lower bound for absence in $\cB$ outside the
indices gives the factor
$J_{\cB}^{-2}(1-O(1/R_0))$ or more. We must also
exclude primes there dividing $hct$. Conditional on the
matrix data at such a prime, the exceptional fraction
among the inserted prime classes is $O(1/p)$, by the same
quadratic tests, using a lift if $p\mid c_i$. This follows
by \eqref{eq:BT} in the enlarged modulus, and the bound
holds also when $p\mid h$ since then $p\nmid c_i$.
To subtract the loss retain the sieve on the other
primes. With its majorant \eqref{eq:collision}, the
product of excess factors has bounded second moment
over the inserted primes by \eqref{eq:excess}, on the
scale of \eqref{eq:price}. The number of failed tests
at primes of $hct$ in $\cB$ has second moment
$O(R_0^{-1/2})$ on the same scale by
\eqref{eq:tailh}, \eqref{eq:indices} and
\eqref{eq:BT} with up to two extra primes. Here
$2\sigma+2\theta_0<a_1/2$ and coinciding tests can
use the single prime bound. Hence the relative loss
is $O(R_0^{-1/4})$ by Cauchy--Schwarz. This calculation
is in the model after comparison of the sum of the
individual losses, so it only requires reserving one
extra prime in the box comparison.

These estimates give a lower bound for the first
moment of $\mathcal A$, also when multiplied by
$\mathcal A_0$, equal to the corresponding moment
with $\mathcal A$ replaced by $\mathcal A_0$ up to
the error on the right of \eqref{eq:var}. Indeed the
factors $J_{\cB}$ cancel the sieve probabilities,
and the $\log R_0$ factors are included in $\mathcal A_0$.
The box comparison adds the relative error $\epsilon_1$,
while the distribution error is negligible. The
upper bound from \eqref{eq:collision} and
\eqref{eq:excess} also gives $O(Y)$ for the first
moment after summation over the removed primes.

\subsect{Two different triples}
In $\mathcal A^2$ the two scales need not agree.
Distinct triples $(J,c,t)$, $(J',c',t')$ give distinct
directions of $F$. Indeed
$t a_J/c=t'a_{J'}/c'$ would first give $a_J=a_{J'}$ by
taking valuations in $S$, since all four indices avoid
those primes. Then $c=c',t=t'$ by $\gcd(c,t)=\gcd(c',t')=M$.
The directions remain distinct at all the inserted
primes, as the determinant after clearing the small
denominators is nonzero of size at most
$X^{4\theta_0+o(1)}$. If one such prime is repeated in
the two triples the joint probability is $O(1/p_i^2)$.
This case is negligible even if we drop the progression
conditions and count all four indices freely. The sum
for the repeated prime is $O(X^{-a_1})$, the other
prime reciprocal sums are bounded and the number of
index choices is at most $X^{8\theta_0}$. All choices
of small subsets together cost $X^{o(1)}$.

With distinct inserted primes, the new divisibilities
at these primes have the probabilities in the two rules
for $\mathcal A_0$. Lemma~\ref{lem:fresh} for the two
$F$ lists gives the independent laws up to negligible
error outside $S$. At $S$ take the upper bound ignoring
possible failures of disjointness. An intersection
between the two new lists outside $S$ has negligible
probability by the same lemma. For these comparisons
we may first bound the sums over the large primes by
\eqref{eq:price}, leaving at most powers of $L$.

Given these lists and the four fair assignments, each
new direction for a complementary factor depends on
its own inserted prime. A rational equality between
two new directions or with an old one costs at most
one value of such a prime, which is negligible as in the
first moment. We can now drop the count restrictions
on the four $r_i$ and omit their decreasing factors at
previously seen primes. The expectation of the four
remaining $W_v$ factors is at most $1+o(1)$ by
Lemma~\ref{lem:fresh}, uniformly in the earlier choices.

On $\cB$ omit the primes of the indices of both triples.
Apply \eqref{eq:collision} to the four directions.
For each pair one inserted prime is free, even after
the $F$ lists and assignments have been specified.
Its fractional linear map is invertible modulo the
primes in question by \eqref{eq:dirs}. Therefore
\eqref{eq:excess} bounds the relative excess by
$O(1/R_0)+o_{R_0}(1)$ on the scale of the sums of
\eqref{eq:price}. In the main term we have kept the
actual sums over the allowed large primes. Thus the
contribution of distinct triples is at most that of
$\mathcal A_0^2$ up to the error in \eqref{eq:var}.

\subsect{A repeated triple}
For a fixed triple only boundedly many inserted prime
pairs can occur on one matrix, as $F$ has polynomial
size. This holds throughout the boxes. The norm is
nonzero by anisotropy of $Q$ over the rationals and
the determinant condition. Given the large primes
each assignment is unique by Section~\ref{sec:choices}.
Consequently for a repeated triple we can use the
first moment times a constant times the maximum term,
including its factor $HL/N$. By the count windows and
\eqref{eq:many}, this maximum is at most
\[
  \frac{HL}{N}L^{I(z)+2I(v)-4u\log 2+o(1)}
       \le L^{\beta+2-2\log2+I(z)+2I(v)-4u\log2+o(1)}=o(1)
\]
by \eqref{eq:budgetforth}. In particular the repeat
cost is $o(Y)$.

To specify the cancellation in the proof of \eqref{eq:var},
let $T_0$ be the main term of a box times the model sum
of $\mathcal A_0^2$, including the two removed primes.
The bound for $T_0$ is $O(Y)$ by \eqref{eq:mean} and
the bounded sum of the two reciprocal prime weights.
With $E_0=(\epsilon_1+R_0^{-1/4})Y+o_{R_0}(Y)$, the
three estimates in this box are
\[
  \sum\mathcal A^2\le T_0+O(E_0),\qquad
  \sum\mathcal A\mathcal A_0\ge T_0-O(E_0),\qquad
  \sum\mathcal A_0^2=T_0+O(E_0).
\]
Here the first sum uses the repeated-triple bound on
actual matrices. The second uses the lower comparison
outside the indices and an upper comparison for the
loss at their primes. The last uses no exterior sieve.
The main terms cancel. Returning to the ranges by
nonnegativity of the square proves \eqref{eq:var}. No selection by sign was made
in this estimate. Apply it now to the whole groups
selected at the start of the proof. By \eqref{eq:mean}
and Cauchy--Schwarz the sum of $\mathcal A$ there is
$\gg Y$, taking first $\epsilon_1$ sufficiently small,
then $\sigma$ as in Section~\ref{sec:local}, then $R_0$
sufficiently large and $X$ sufficiently large. On
each group the sum of $\mathcal A$ over its $N$ members
is precisely $HL$ times the path weight from that group.
This proves a lower bound $\gg Y/(HL)$ for each $h$.
Summing over $\gg H$ indices gives Proposition~\ref{pr:forward}.
\end{proof}

\section{Counting backwards from one argument}\label{sec:first}

\begin{proof}[Proof of Proposition~\ref{pr:reverse}]
Fix $K$. Subdivide the ranges of exponents for $q_1,q_2$
into intervals of length at most $\theta_0/10$. For each
pair of subintervals the four large primes now lie in
disjoint ranges. This uses $p_i=q_i K X^{o(1)}$.
By Cauchy--Schwarz we can work in one such case at a time,
since their number is bounded. Exchanging the branches
if necessary, take the output from $i=1$. Exchanging
$d,e$ and $t,c$ together preserves \eqref{eq:basic}
with $m_1,m_2$ exchanged. We use only separation of
the two ranges of removed primes and the same lower
bound $X^{a_1}$ in either order.

\subsect{The directions seen from the output}
Put $D=D_1,E=E_1,r=r_1$ and let $j=0$ for the position
$y=y_1,d_*=D$ or $j=1$ for $y=y'_1,d_*=E$. Write $D'$
for the missing factor given in \eqref{eq:missing}.
Take columns $V_*,W$ of determinant one with
$Q(V_*)=d_*$, $Q(W)=Ar$ and cross term $2Ay+B$.
For each $c$ put $V_0=V_*-jcW$. Then
\[
           Q(V_0)=D,\qquad Q(V_0+cW)=E .
\]
Thus $D'$ is the norm on the direction $(1,(-1)^j c)$
in these original columns.

Given an inverse assignment $I=S(d)\subset S(DE)$, we have
\begin{equation}\label{eq:inverseprime}
      s_1=\frac{p_1}{q_1}\frac{U(S(D))}{U(I)},\qquad
                   d=D/s_1,\qquad F=E s_1 .
\end{equation}
For each $h$, $t\equiv h s_1\bmod c_0$ gives $O_M(1)$
candidates for $t$ in the interval. The remaining directions
come from
\begin{equation}\label{eq:revdir}
 \begin{split}
       Z&=w_1 V_0+h s_1 W,\qquad e=Q(Z)/s_1,\\
       A h^2s_1s_2 r_2&=Q(V_0-w_2 Z).
 \end{split}
\end{equation}
Indeed $tV_0+cZ=h s_1(V_0+cW)$ and
$\det(V_0,Z)=h s_1$. With the form divided by $s_1$
we recover \eqref{eq:recover} and then \eqref{eq:rational}.
In particular the direction of $e$ is fixed before we
specify $q_2$. The direction for $r_2$ will be a fractional
linear function of $q_2$.

\subsect{The terms to count}
The large primes satisfy
\[
\begin{array}{c|c|c|c}
 j&\text{dividing }d_*&\text{dividing }D'&\text{dividing }e\\ \hline
 0&p_1&q_1,p_2&q_2\\
 1&q_1,p_2&p_1&q_2
\end{array}
\]
by \eqref{eq:si} and \eqref{eq:inverseprime}.
Only boundedly many choices of the primes on $d_*$
are possible, by their sizes. For clarity let $B_{\mathbf p}$ be
the contribution with one such tuple $\mathbf p$ fixed,
zero unless every prime in it divides $d_\ast$.
Pointwise on an actual output,
\[
        B_K^2=\left(\sum_{\mathbf p}B_{\mathbf p}\right)^2
            \ll\sum_{\mathbf p} B_{\mathbf p}^2
\]
within the subdivision under consideration. Thus the
two copies may use the same primes on $d_\ast$, keeping
their divisibilities once. The implicit constant follows from the
height bound on $d_\ast$ and the power lower bound on
each prime. No such reduction is made for $c$.

Upon removal of $W_u(d_*)V(r)$, the weight of an inverse
choice in $B_K$ is, by \eqref{eq:change},
\begin{equation}\label{eq:backweight}
   W_u(D')\,\pi_{1/(1+z)}(I; S(DE))\,
                 \pi_{1/2}(J_2;S(eF))\,V(r_2).
\end{equation}
In bounding the moments we keep the following necessary
tests. The lists of $D,E,r$ are regular, disjoint and
of the required sizes. Choose the subset $I$ as in
\eqref{eq:inverseprime}, leaving its complement for $F$,
and require the sizes of $S(d)$ and $S(F)$. Impose the
large prime divisibilities in the table, the two ratio
conditions of \eqref{eq:si} and the congruences
\[
      t\equiv h s_1\bmod c_0,\qquad h s_2\equiv c\bmod t_0 .
\]
Keep the index coprimalities and reciprocal sum bounds,
including avoidance of the small lists. Read $S(e)$ from
\eqref{eq:revdir}, keeping disjointness and size conditions
within this path, and choose $J_2$ on $S(eF)$.
Apply the complementary factor tests for $r,r_2$, omitting
the tests up to $R_0$ in box upper bounds. These rules
only need the modular and list data of Section~\ref{sec:local}.
We can use them to upper bound any of the nonnegative
pieces below, even though dropping other conditions
may introduce choices which do not give paths.

\subsect{A single return and two distinct indices}
In the model, the large primes on $d_*$ have bounded
total cost, by summing $2/(p+1)$ over their intervals
of powers. At the other large primes the columns tested
are locally primitive, with unit multipliers on the form.
In particular $Z$ is primitive at $q_2$ since $h s_1$
is a unit there in the basis $V_0,W$.

Fix two indices $c\ne\widetilde c$. First take the case
where none of the other large primes are shared and the
two directions of $e$ are distinct. Their prime divisibility
tests are at separate primes, each of probability $2/(p+1)$.
We evaluate the bound in the following order.

\begin{enumerate}
\item Read the small lists of $d_*,Ar$ and the two
missing factors. Their directions are distinct. The
expectation of the product of their four small prime
weights with parameters $u,v,u,u$ is $O(1)$ by
Lemma~\ref{lem:fresh}. We use this after bounding
the remaining sums uniformly in these lists.
\item In each return take the assignment $I$ with
its probability in \eqref{eq:backweight}. One of
$p_1,q_1$ is new and must lie in an interval of fixed
ratio since the other prime and the small products are
known. The sum of $2/(p+1)$ is $O(1/L)$ there by
Chebyshev's bound. If $p_2$ is new it costs $O(1)$ on
its range of powers. Now $s_1$ is determined. Take
the $O(H)$ possible pairs $h,t$ per return.
\item Read the small lists of the two $e$ values.
They carry no weights other than the assignment
probabilities. Thus their conditional distribution can
be arbitrary, including at the previously seen primes.
Given them, the probabilities of the $J_2$ sum to at
most one per return. For given $J_2$, the prime $q_2$
is in an interval of fixed ratio by \eqref{eq:si} and
in one unit class modulo $t_0$ by \eqref{eq:lift}.
The cost is $O(1/(KL))$ by \eqref{eq:BT}, since
$\varphi(t_0)\asymp K$. At this step $p_2$ is already
known, which is why we use the removed prime $q_2$.
\item The last direction in \eqref{eq:revdir} depends
on $q_2$ through $w_2$, an affine function of $1/q_2$
with nonzero coefficient. An equality over the rationals
with a previous direction or with its counterpart in
the other return costs at most one value of that
prime. Its relative cost against $1/(KL)$ is
$O(KL X^{-a_1})$, still negligible with any powers
of $L$. For the other choices bound the two $W_v(r_2)$
by ignoring decreasing factors at previously seen
positions and removing the count restrictions. The
conditional expectation on the new positions is at
most $1+o(1)$ by Lemma~\ref{lem:fresh}.
\end{enumerate}

For the exterior sieve we have three directions, that
of $W$ and the two last directions of \eqref{eq:revdir}.
Away from primes of the indices the basis $V_0,Z$
remains invertible and the coefficient of $1/q_2$
in $w_2$ is a unit. Thus \eqref{eq:excess} applies to
each pair with a free prime $q_2$ from step 3. We retain
the cost $O(1/(KL))$ per return with an additional
factor $O(J_{\cB}^{-3})$ for the three absences.
The factors of $V$ cancel this up to $(\log R_0)^3$.
For the order of summation, we first use the uniform
small prime bounds of step 4, then sum the excess
over the $q_2$ in step 3, keeping the probabilities
of the previously read lists. The small prime model
and the exterior sieve have disjoint moduli.

For $c,\widetilde c$ fixed we have therefore obtained
the model bound
\[
                    \ll(\log R_0)^3 (H/(K L^2))^2.
\]
Summing over the two indices and applying the box comparison
gives the bound in \eqref{eq:reverse} for this case. With
only a single return the same steps, without repetition
conditions and with two absences, give
\begin{equation}\label{eq:backfirst}
         \sum W_u(d_*)V(r) B_K
                    \ll (\log R_0)^2 X H/L^2 .
\end{equation}

\subsect{Repeated primes and repeated directions}
In negligible terms with a power saving in $X$ we may
bound the weights by $L^{O(1)}$, discard the exterior
sieve and use $X^{o(1)}$ for the number of short lists
and subsets. Unrestricted reciprocal sums on the large
prime ranges are bounded. For a large prime common to
the two returns we keep at least one divisibility, and
check whether more can be gained.

When $c\ne\widetilde c$, a prime shared between the
two missing factors sees distinct directions, since
it exceeds $2K$. Its cost is $O(1/p^2)$, giving a
saving $O(X^{-a_1})$ in the sum. This suffices even
counting both $c,t$ and their counterparts freely at
cost $O(X^{8\theta_0})$.

Next, the slope of $Z$ in the fixed basis $V_*,W$ is
\begin{equation}\label{eq:slope}
                    \frac{c h s_1}{h s_1-t}-jc .
\end{equation}
The denominator is nonzero, since $s_1$ has a large
prime in the numerator and one in the denominator.
If the new prime among $p_1,q_1$ is different in the
two returns, fix all other data up to this step,
including the indices and small subsets. The slope
is a nonconstant fractional linear function of that
prime. Hence an equality of the two slopes forces at
most one value, at cost $O(X^{-a_1})$. Here we may
fix $t$ before that prime and sum it freely. If $c\ne
\widetilde c$ and the new prime is shared, the previous
paragraph already applies.

For distinct directions of $e$ over the rationals,
a repeated $q_2$ costs $O(1/q_2^2)$ unless it divides
the determinant of these directions. This determinant,
after clearing denominators that are units at $q_2$,
is independent of both choices of $q_2$ and has
polynomial size. Only boundedly many primes in the
range can divide it, so their sum at cost $O(1/q_2)$
is also $O(X^{-a_1})$. The disjoint ranges for the
four large primes ensure there are no other types
of shared large primes.

If $c=\widetilde c$ with distinct directions of $e$
and two different $q_2$, the two final progression
tests still cost $O(1/(KL))$ each, given the small
subsets and earlier primes. There are now only $O(K)$
choices of $c$. The saving $1/K$ suffices even with
$X^{o(1)}$ for the other costs, using the $O(H)$
actual choices of $h,t$ per return after fixing $s_1$.

\subsect{The same direction at the same index}
We are left with $c=\widetilde c$, equal slopes
\eqref{eq:slope} and the same new prime among $p_1,q_1$.
Recall that the primes marked on $d_*$ were fixed for
both copies. The list $S(DE)$ is common and the indices
of both returns avoid it. Equality of slopes gives
\[
                    \frac{t}{h s_1}
                        =\frac{\widetilde t}{\widetilde h\widetilde s_1}.
\]
The ratio $s_1/\widetilde s_1$ is supported on $S(DE)$,
while $t\widetilde h/(\widetilde t h)$ is prime to this
list. Hence $s_1=\widetilde s_1$, $I=\widetilde I$ and
$t/h=\widetilde t/\widetilde h$. Since $(h,t)=M$ in both
returns, $h,t$ are identical. We have the same $d,F,e$.

On actual paths there are now only boundedly many
choices for $p_2,q_2$, and each fixes $J_2$ by the
uniqueness in Section~\ref{sec:choices}. We use this
bound before the box comparison and retain all count
windows. Thus this last part is at most \eqref{eq:backfirst}
times a constant times the maximum of \eqref{eq:backweight}.
This maximum is at most
\[
          L^{I(u)+I(v)-\mathcal H(1,z)-\mathcal H(u,u)+o(1)}
                       =o(H/L^2)
\]
by \eqref{eq:budgetback}, since the sizes of the two
lists in the inverse assignment have parameters $1,z$
and those in the other assignment have parameters $u,u$.
This completes the proof of Proposition~\ref{pr:reverse}.
\end{proof}

\section{Placing the four arguments in a given interval}\label{sec:last}

\begin{proof}[Conclusion of the proofs of Theorems~\ref{th:sign}
and \ref{th:general}]
In the case of a witness, Section~\ref{sec:count} gives
each sign on $\gg X$ arguments in fixed size ranges.
To obtain the result in $(aX,bX]$ we explain how to
choose the real intervals in the construction. Use
height $X'=D_0' X$ throughout the proof for a large
fixed constant $D_0'$. Put $T=(a+b)X/2$ and
\[
                x_i=m_i/(A c_i),\qquad \xi_i=D_i/m_i .
\]
Then $x_i\asymp X'$ by \eqref{eq:basic}, before imposing
any conditions on the size of $s_i$. Equations
\eqref{eq:terminal} give, uniformly for $1/2<\xi_i<1$,
\[
              y_i=x_i(1-\xi_i),\qquad
              y'_i=x_i(1/\xi_i-1)+O_P(1).
\]
Choose $D_0'$ so large that taking $\xi_i=1-T/x_i$
gives $y_i=T$ and $y'_i=T+O(T^2/x_i+1)$ in the
middle third of the interval. Now $1-\xi_i$ is bounded
away from zero by a constant depending on $D_0'$.
Both arguments stay inside the interval if we change
$\xi_i$ by a sufficiently small fixed amount.

The required centre of $s_i H/c_i$ is a positive
continuous function of
\[
      n/(HX'),\quad d/(HX'),\quad e/(HX'),\quad h/H,\quad c/t
\]
on compact ranges of positive numbers. Here $H$ and
the other parameters are evaluated at $X'$.
Take fixed short intervals of positive length for
$c/K,t/K$ in $[1,2)$ near the same point. Subdivide
the other scaled variables into finitely many sufficiently
small boxes. On each, even allowing a small additional
logarithmic change of $d,e$, we can use common intervals
$\cI_1,\cI_2$ in \eqref{eq:si} with fixed positive lengths
that put all four arguments in $(aX,bX]$.
This follows by uniform continuity and the margin above.

For each $h$, among the starting incidences after choosing
the primes $q_i$, retain a box with a fixed positive
fraction of their number. Then use \eqref{eq:group}
with $\delta_1$ small enough for the additional variation.
The upper bounds by matrix boxes do not require a test
of membership in this chosen real box. They only use
the resulting fixed intervals for $s_i H/c_i$.
The number of groups is still $O(L)$. The index counts
and prime estimates allow the fixed intervals just chosen,
with constants depending on their widths. In particular
the proof only uses $D_i,E_i,m_i\asymp KX'$ and
$r_i\asymp X'/K$, which hold here. Choose $\epsilon_1$
after these widths, then $\sigma$, then $R_0$, and finally
take $X$ sufficiently large. None of the exponents in
\eqref{eq:budgetback} or \eqref{eq:budgetforth} change.
This proves \eqref{eq:sign} with the desired localisation.

For Liouville a witness exists by Section~\ref{sec:places}.
On squarefree values the two functions $\lambda$ and $\mu$
coincide. For a general completely multiplicative sign
the other case of Proposition~\ref{pr:places} gives the
result on a progression for each sign, including the
squarefree restriction when applicable. This completes
both proofs.
\end{proof}

The argument uses a negative product to guarantee one
occurrence of each sign among four outputs. The return
estimate bounds multiplicity after this choice. It does
not compare the multiplicities of the two signs or give
an asymptotic formula for either count.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, drafting the manuscript, testing finite identities,
checking the references and conducting internal reviews.
These are proposed proofs. No part is claimed to have been
verified and understood by a human. The results in this paper
have not been formally verified in Lean.

\end{document}